\documentclass[aps,pra,onecolumn,notitlepage,11pt,nofootinbib,nobibnotes,amsmath,amssymb]{revtex4-2}
\usepackage{booktabs}
\usepackage{color}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\hypersetup{pdftitle={Polynomial-time cooling of frustrated two-dimensional quantum Hamiltonians},
 pdfauthor={Salvatore Tirone}}
\newtheorem{thm}{Theorem}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}

\newcommand{\pf}{\par\noindent\textit{Proof.}\enspace}
\newcommand{\fin}{\unskip\nobreak\hfill\(\square\)\par}
\newcommand{\lead}[1]{\par\smallskip\noindent\textit{#1.}\enspace}
\newcommand{\id}{\mathbb I}
\newcommand{\ind}{\mathbf 1}
\newcommand{\ee}{\mathrm e}
\newcommand{\ii}{\mathrm i}
\newcommand{\dd}{\mathrm d}
\newcommand{\Trc}{\operatorname{Tr}}
\newcommand{\Dtr}{D_{\mathrm{tr}}}
\newcommand{\spec}{\operatorname{spec}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\ketv}[1]{\lvert #1\rangle}
\newcommand{\brav}[1]{\langle #1\rvert}
\newcommand{\op}[2]{\ketv{#1}\!\brav{#2}}
\newcommand{\proj}[1]{\op{#1}{#1}}
\newcommand{\nm}[1]{\left\lVert #1\right\rVert}
\newcommand{\vac}{\ketv{\varnothing}}
\newcommand{\gen}{\mathcal L}
\newcommand{\diss}{\mathcal D}
\newcommand{\dr}{\mathfrak D}
\newcommand{\latt}{\Lambda_n}
\newcommand{\bonds}{\mathcal B_n}
\newcommand{\fil}{\mathcal F}
\newcommand{\calQ}{\mathcal Q}
\newcommand{\auxg}{\mathcal K}
\newcommand{\res}{\mathcal R}
\newcommand{\err}{\mathcal E}
\newcommand{\hh}{\widehat h}
\newcommand{\nw}[1]{\left\Vert #1\right\Vert_{\mu}}
\newcommand{\outI}{\mathsf P_{\mathcal I}}
\newcommand{\bellt}{\mathfrak b}
\newcommand{\ww}{\mathsf W}
\newcommand{\bb}{\mathsf B}
\newcommand{\mm}{\mathsf M}
\newcommand{\llzero}{\mathsf L}
\newcommand{\matG}{\mathsf G}
\newcommand{\matS}{\mathsf S}
\newcommand{\negc}{R^-}
\newcommand{\posc}{R^+}
\newcommand{\doiLink}[2]{\href{https://doi.org/#1}{#2}}
\newcommand{\arx}[1]{\href{https://doi.org/10.48550/arXiv.#1}{arXiv:#1}}
\allowdisplaybreaks[2]
\definecolor{coolink}{rgb}{0.09,0.19,0.29}
\definecolor{coolteal}{rgb}{0.00,0.38,0.37}
\definecolor{coolpale}{rgb}{0.90,0.96,0.95}
\definecolor{coolwall}{rgb}{0.78,0.32,0.06}
\definecolor{coolwire}{rgb}{0.55,0.63,0.68}
\newcommand{\cooltext}[3]{\put(#1,#2){\makebox(0,0){#3}}}
\newcommand{\coolrow}{\multiput(0,0)(12,0){7}{\circle*{5}}}
\newcommand{\coolgrid}{%
  {\color{coolwire}\linethickness{.55pt}%
   \multiput(0,0)(12,0){7}{\line(0,1){72}}%
   \multiput(0,0)(0,12){7}{\line(1,0){72}}}%
  \put(0,0){\coolrow}\put(0,12){\coolrow}\put(0,24){\coolrow}%
  \put(0,36){\coolrow}\put(0,48){\coolrow}\put(0,60){\coolrow}%
  \put(0,72){\coolrow}}
\newcommand{\coolflipped}{%
  \rlap{\color{coolteal}\circle*{6}}{\color{white}\circle*{3.5}}}
\newcommand{\coolfive}{%
  \put(0,0){\coolflipped}\put(12,0){\coolflipped}%
  \put(24,0){\coolflipped}\put(36,0){\coolflipped}\put(48,0){\coolflipped}}
\newcommand{\cooloutline}[1]{%
  {\color{coolwall}\linethickness{1.15pt}\framebox(#1,#1){}}}

\begin{document}
\title{Polynomial-time cooling of frustrated two-dimensional quantum Hamiltonians}
\author{Salvatore Tirone}
\email{salvatore.tirone@inria.fr}
\affiliation{Quriosity, INRIA Saclay, 1 Rue Honor\'e d'Estienne d'Orves, 91120 Palaiseau, France}
\date{14 December 2026}
\begin{abstract}
We prove that a bath with energy-filtered local probes prepares the unique ground state of two families of quantum magnets on periodic square lattices from any initial state. Both families are frustrated at nonzero transverse exchange for the bond decomposition used here. For a positive-field Suzuki--Fisher magnet with longitudinal coupling \(J>0\), the smallest square probe side that suffices uniformly in lattice size at zero transverse exchange is the least integer \(k\) with \(k^2-4Jk>1/32\). This threshold depends on the bath cutoff. The same side suffices on a size-independent interval of weak transverse exchange whose width is implicit. For a spin-one antiferromagnet with single-ion anisotropy seven and longitudinal exchange one, a computer-assisted proof establishes single-site cooling for \(0\le x=y\le7/20\) or \(0\le x\le1/5,\ |y|\le x\) on squares of side at least three. A whole-lattice patch covers the \(2\times2\) torus.
An exact identity for overlapping frequency windows controls interference between incoming energies. Together with model-specific bounds, it gives exponential decay of the mean excess energy. For fixed couplings and bounded patch size in these regimes, the circuit prepares \(N\) spins to global trace distance \(\varepsilon\) with gate count and ancillary space polynomial in \(N\) and \(1/\varepsilon\). The ideal dissipative time is \(O(\log(N/\varepsilon))\). The circuit requires neither a ground-energy estimate nor postselection.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

How many spins must a cold bath be able to change at once to prepare the ground state of a quantum magnet? Consider a ferromagnet in a field, with every spin initially pointing against the field. Reversing a single spin can cost more in broken bonds than it saves in field energy. A bath that permits only energy-lowering single-spin flips then leaves this excited state unchanged. Reversing a sufficiently large square of spins can release energy because the field gain scales with the area while the bond cost scales with the perimeter. Even in this simple limit, the ability to prepare the ground state depends on the moves available to the bath.

Interference introduces a second obstruction. Transitions from different incoming energies can reach the same final state. A list of allowed transitions out of each energy eigenstate therefore cannot establish a cooling rate for a coherent input. We study how the support of a bare probe and the energy resolution of the bath together determine whether a fixed target Hamiltonian can be cooled from every initial state.

\subsection{Relation to previous work}

Spectral filtering gives efficient preparation when a suitable initial overlap and spectral information are available \cite{LinTong}. Engineered dissipation offers another route to entangled states \cite{Kraus,Verstraete}. Ding, Chen, and Lin \cite{DCL} developed a ground-state algorithm using energy-filtered jumps and a resettable ancilla. Their approach allows preparation even at zero initial overlap. Related methods have been applied to electronic structure \cite{LiZhanLin} and implemented on a trapped-ion processor for Ising chains of up to 19 spins \cite{Seki}. Quasiparticle kinetics \cite{Quasi} and direct evolution with a reusable bath qubit \cite{DZPL} provide complementary approaches to cooling.

The closest rapid-mixing result is Theorem~8 of Zhan \textit{et al.}~\cite{Zhan}. They prove a logarithmic mixing-time bound in trace distance from every initial state for sufficiently weak local perturbations of a product Hamiltonian in any fixed spatial dimension, using single-spin flips and a smooth filter. We keep the longitudinal interaction fixed, prescribe the bare probes, and ask which probe sizes and transverse couplings admit a uniform rate.

\subsection{Main contributions}

Write \(E_0\) for the ground energy, \(h=H-E_0\id\) for the excess energy, and \(\gen\) for the generator of the cooling dynamics. Our main estimates take the form
\[
                 -\gen^*(h)\succeq\gamma h,\qquad \gamma>0 ,
\]
where \(\gen^*\) is the trace adjoint and \(\gamma>0\) is independent of lattice size. This is the exponential stability condition of Pan \textit{et al.}~\cite{Pan} with \(h\) as Lyapunov observable. Chen \textit{et al.}~\cite{ChenMin} use a related bound on the negative energy gradient away from the ground space. We establish the inequality for the bath and parameter ranges below. Combined with a uniform spectral gap, it gives the preparation guarantee in Theorem~\ref{thm:prep}.

\lead{An exact energy-loss identity}
We combine energy-filtered probes with a continuum of overlapping rectangular frequency windows. Frequency resolution by a family of jumps also occurs in coarse-grained master equations \cite{Mozgunov,ChenMin}. Here the midpoint of the overlap of two windows gives exactly the energy factor multiplying their interference term. Lemma~\ref{lem:midpoint} expresses the energy loss as a positive sum of squared amplitudes on the full Hilbert space. This proves that the mean energy cannot increase. The central task in each application is to obtain a strictly positive rate relative to \(h\).

\lead{Stability under quantum perturbations}
Theorem~\ref{thm:stable} starts with an interacting classical Hamiltonian whose excess energy is at least a positive constant times the number of spins differing from the reference configuration. In each configuration, consider all patches whose reset to the reference pattern would release at least \(\tau\), for some fixed \(\tau\) above the bath cutoff \(\nu\). Suppose the sum of these releases, normalized as in Eq.~\eqref{eq:release}, is at least a fixed fraction of the excess energy. Under the locality and gap hypotheses of Sec.~\ref{sec:criterion}, this classical estimate implies a size-independent cooling rate for sufficiently small quantum perturbations. The proof projects the bath records onto smooth test functions while leaving the implemented windows unchanged. The criterion extends to fixed-dimensional hypercubic tori.

\lead{A sharp probe size for a Suzuki--Fisher magnet}
Equation~\eqref{eq:sf} belongs to the Suzuki--Fisher class~\cite{SF}. Bravyi, Gosset, Liu, and Wong~\cite{BGLW} proved a gap bound for this class and gave an adiabatic algorithm for estimating the ground energy. We characterize the probe size needed for cooling at the fixed target Hamiltonian. For any fixed longitudinal strength \(J>0\), however large compared with the field, the least square side \(k\) that works uniformly in size on an exchange interval containing zero is the least integer satisfying
\[
                         k^2-4Jk>\nu ,
\]
where \(\nu=1/32\) is the bath cutoff. Theorem~\ref{thm:sf} proves necessity at zero transverse exchange and sufficiency on a size-independent interval of weak transverse exchange. Its width is implicit.

\lead{Explicit intervals for the spin-one antiferromagnet}
Equation~\eqref{eq:spin} generalizes the zero-field single-ion model of Zhang \textit{et al.}~\cite{Zhang} by allowing anisotropic exchange. We fix the longitudinal bond strength at one even as the transverse couplings vanish. On every periodic square of side \(n\ge3\), Theorem~\ref{thm:spin} certifies the same two single-site probes throughout \(0\le x=y\le7/20\) and \(0\le x\le1/5,\ |y|\le x\). The proof at \(7/20\) bounds the creation and deletion amplitudes together on the same input. It reduces the remaining numerical estimates to finite inequalities checked with rational arithmetic. Proposition~\ref{prop:fourspins} covers \(n=2\) using a four-spin patch.

At nonzero transverse exchange the two families are frustrated for the bond decomposition in Sec.~\ref{sec:frust}, and the ground state is entangled across every nontrivial cut. Section~\ref{sec:picture} explains the algorithm before its formal definition. Table~\ref{tab:summary} collects the rates, and Sec.~\ref{sec:circuit} gives the circuit cost.

\section{Probes, energy resolution, and stopping time}\label{sec:picture}

The circuit repeatedly couples the spins to a fresh auxiliary system and discards that system after each interaction [Fig.~\ref{fig:cooling}(a)]. The fresh ancillas act as a cold bath.

\lead{Why discarding the ancilla matters}
For a two-level spin, prepare an identical ancilla in its lower level. Choose an interaction that preserves the joint ground state and transfers an excitation from the spin to the ancilla with probability \(p>0\). A reused ancilla could return that excitation.

With a fresh ancilla at each step, the excited population after \(m\) contacts is its initial value times \((1-p)^m\). No measurement is needed. Discarding the ancillas allows even an initially mixed register to approach a pure state.

\begin{figure}[t]
\centering
\begingroup
\setlength{\unitlength}{.0022\linewidth}%
\sffamily\small\color{coolink}%
\begin{picture}(450,222)
 % The two lines label registers. Only the spin register is reused.
 \put(4,212){\makebox(0,0)[l]{\bfseries (a) One cooling step}}
 \cooltext{225}{212}{\footnotesize\color{coolteal}Repeat until time \(T\)}
 {\color{coolteal}\linethickness{.85pt}%
  \put(340,185){\line(0,1){16}}\put(340,201){\line(-1,0){230}}%
  \put(110,201){\vector(0,-1){16}}}
 \put(99,181){\makebox(0,0)[r]{Spin register}}
 \put(99,151){\makebox(0,0)[r]{Fresh ancilla}}
 \put(351,181){\makebox(0,0)[l]{Keep the spins}}
 \put(351,151){\makebox(0,0)[l]{Discard the ancilla}}
 {\linethickness{.85pt}%
  \multiput(106,151)(0,30){2}{\vector(1,0){50}}%
  \multiput(294,151)(0,30){2}{\vector(1,0){50}}}
 \put(156,142){\color{coolpale}\rule{138\unitlength}{48\unitlength}}
 \put(156,142){\color{coolteal}\linethickness{.85pt}\framebox(138,48){}}
 \cooltext{225}{173}{\bfseries Energy-filtered}
 \cooltext{225}{159}{\bfseries interaction}
 {\color{coolwire}\linethickness{.45pt}
  \put(4,129){\line(1,0){442}}\put(225,6){\line(0,1){111}}}
 % Both panels start with all spins reversed. Each line is a lattice bond.
 \put(4,112){\makebox(0,0)[l]{\bfseries (b) Flip one spin}}
 \put(240,112){\makebox(0,0)[l]{\bfseries (c) Flip a \(5\times5\) square}}
 \put(11,17){\coolgrid}
 \put(47,53){\coolflipped}
 \put(41,47){\cooloutline{12}}
 \put(247,17){\coolgrid}
 \put(259,29){\coolfive}\put(259,41){\coolfive}\put(259,53){\coolfive}
 \put(259,65){\coolfive}\put(259,77){\coolfive}
 \put(253,23){\cooloutline{60}}
 \cooltext{155}{82}{1 spin restored}
 \cooltext{155}{65}{4 mismatched bonds}
 \cooltext{155}{43}{\(d=1-4=-3\)}
 \cooltext{155}{23}{\color{coolwall}\bfseries Blocked}
 \cooltext{389}{82}{25 spins restored}
 \cooltext{389}{65}{20 mismatched bonds}
 \cooltext{389}{43}{\(d=25-20=5\)}
 \cooltext{389}{23}{\color{coolteal}\bfseries Allowed}
\end{picture}
\endgroup
\caption{Cooling from an arbitrary input. (a) Only the spins are kept between interactions. (b) and (c) show two possible changes to the same initial configuration in the classical Suzuki--Fisher magnet at \(J=1\). Initially all spins oppose the field (filled circles). Each restored spin (open circle) saves one unit of energy. Each bond crossing the outline costs one. The filter admits only the move with sufficient energy loss \(d\). Unchanged periodic bonds are omitted.}
\label{fig:cooling}
\end{figure}

\lead{Which spins can change together}
A bare \emph{probe} specifies a possible change on a patch. An \emph{energy filter} accepts a transition only if its loss \(d\), the initial energy of the entire magnet minus its final energy, exceeds the cutoff.

For example, set \(J=1\) and suppress transverse exchange in Eq.~\eqref{eq:sf}. Starting with all spins against the field, reversing one spin saves one unit of field energy but creates four mismatched bonds. The loss is \(1-4=-3\). Reversing a \(5\times5\) square in a larger lattice gives \(25-20=5\) [Fig.~\ref{fig:cooling}(b),(c)]. The square probe can connect the two configurations directly.

\lead{How a quantum circuit selects energy losses}
Under time evolution, the relative phase between two energy levels rotates at a rate set by their energy difference. The circuit combines the same probe applied at different evolution times. The weights are chosen so that amplitudes for unwanted energy changes cancel. Section~\ref{sec:circuit} gives a finite approximation with a prescribed simulation error.

\begin{samepage}
For the spin-one magnet on squares of side at least three, two probes per site suffice. One couples \(\ketv0\) to \(\ketv+\), the other \(\ketv0\) to \(\ketv-\). A probe acts on a single spin, but the filter uses the interactions of the entire lattice. This is how the procedure can prepare an entangled ground state even though each bare probe uses a simple local reference state.
\par\end{samepage}

The bath distinguishes energy losses only to finite precision. Picture each loss as leaving a record in a narrow interval centered on \(d\). Nearby losses have overlapping records, so their amplitudes can interfere. Section~\ref{sec:circuit} implements the dynamics averaged over these records without reading them. The proof must account for the interference that survives discarding them.

\lead{When to stop}
The ground state has no lower level to reach. We must exclude every other stationary state. In the regimes proved below, each interval of length \((\log 2)/\gamma\) at least halves the mean excess energy, even for coherent inputs. The gap then bounds the probability of excitation, which in turn controls the error in every measurement probability. The resulting stopping time \(T\) can be fixed in advance.

\section{The cooling channel and its guarantee}\label{sec:algorithm}

\subsection{Data, clock, and error criterion}

Let \(\latt=(\mathbb Z/n\mathbb Z)^2\) with \(n\ge2\), \(N=n^2\), and local dimension \(d_{\rm loc}\). The bond multiset \(\bonds\) has one edge from each site in each positive coordinate direction. Thus \(n=2\) retains parallel bonds. We put \(\hbar=1\) and use the energy units of the Hamiltonians below. The input consists of the local terms of the Hamiltonian \(H=H_n\), a local reference basis containing \(\ketv0\), a patch side \(s\le n\), and an accuracy \(0<\varepsilon\le1/2\). We assume that the local data, the accuracy, and the bounds used to set the running time are efficiently computable to the requested precision. The Suzuki--Fisher result is conditional on the couplings lying in the stated interval. It does not give a procedure for deciding membership in that interval.

For the analysis write
\begin{equation}
 E_0=\min\spec H,\quad h=H-E_0\id,\quad
 \Pi_e=\ind_{\{e\}}(h),\quad P=\Pi_0,\quad Q=\id-P,\quad
 \Delta=\min(\spec h\setminus\{0\}).
 \label{eq:notation}
\end{equation}
Here \(\Pi_e\) projects onto the entire eigenspace at excess energy \(e\). We write \(\vac=\ketv0^{\otimes N}\) for the reference vector. The reference basis is a product basis and \(0_B\) denotes its all-zero string on a patch \(B\). In the applications \(P=\proj{\Omega}\) has rank one. The goal is a density matrix \(\rho_{\rm out}\) satisfying
\(\Dtr(\rho_{\rm out},P)=\frac12\nm{\rho_{\rm out}-P}_1\le\varepsilon\)
on the entire lattice. We use \(\nm{\cdot}\) for the operator norm or Hilbert-space norm according to its argument. The order \(A\succeq B\) means that \(A-B\) is positive semidefinite.

\subsection{Couple, filter, and discard}

Use all \(N\) labelled translates \(B\) of an \(s\times s\) square. For each basis string \(z\ne0_B\) on \(B\), separately label the Hermitian probe
\begin{equation}
 A_\ell=\op{0_B}{z}+\op{z}{0_B},\qquad \ell=(B,z),
 \label{eq:probe}
\end{equation}
with the identity on the complement. Keeping distinct strings in distinct records prevents cancellation between different input strings in a single reset. The size of the bare support is a design choice. Filtering below uses the full target Hamiltonian.

Throughout both applications use the same half-width \(w\), full width \(\nu\), and ramp \(f\),
\begin{equation}
 w=1/64,\qquad \nu=2w=1/32,\qquad f(d)=\min\{1,(d/\nu-1)_+\}.
 \label{eq:ramp}
\end{equation}
Here \(r_+=\max\{r,0\}\) for a real number \(r\), and \(d=e-e'\) is the loss from input \(e\) to output \(e'\). For any scalar function \(g\) define
\(\fil_{H,g}(A)=\sum_{e,e'}g(e-e')\Pi_{e'}A\Pi_e\).
Run the quantum Markov semigroup \cite{GKS,Lindblad}
\begin{align}
 K_{\ell,\omega}&=\fil_{H,g_\omega}(A_\ell),&
 g_\omega(d)&=\nu^{-1/2} f(d)\ind_{\{|d-\omega|\le w\}},\label{eq:jumps}\\
 \gen&=\frac1{s^2}\sum_\ell\int_{\mathbb R}\diss[K_{\ell,\omega}]\,\dd\omega,&
 \diss[K]\,(\rho)&=K\rho K^\dagger-\tfrac12\{K^\dagger K,\rho\}.
 \label{eq:bath}
\end{align}
The clock divides by the number of patch translates containing a given site. A whole-torus patch thus has total weight one per string. At \(s=1\) there is one probe label per site and nonreference symbol. The normalization does not divide by the number of strings. There is no coherent drift term. Section~\ref{sec:circuit} implements the discarded-record channel using real-time simulation, fresh ancillas, and partial traces. Spectral projectors in Eq.~\eqref{eq:jumps} specify the map mathematically and are never queried.

\lead{Why the energy resolution matters}
A jump can connect only higher to lower energies and still increase the mean energy of a coherent input. Consider two excited states that decay to the same ground state. Set \(h=\diag(0,d_1,d_2)\) with \(0<d_1<d_2\). The Hermitian probe \(A=K+K^\dagger\) has lowering part \(K=\op01+\op02\). First combine both transitions in a single jump \(K\). Since \(hK=0\), the restriction of the energy-loss operator to the two excited levels is
\[
 -\diss[K]^*(h)\big|_{\rm exc}
 =\tfrac12\{K^\dagger K,h\}\big|_{\rm exc}
 =\begin{pmatrix}
 d_1 & (d_1+d_2)/2\\
 (d_1+d_2)/2 & d_2
 \end{pmatrix}.
\]
Both diagonal entries are positive, but the determinant is \(-(d_1-d_2)^2/4\). An input in the negative eigendirection therefore gains mean energy initially.

Now filter \(A\) with the windows of Eq.~\eqref{eq:jumps} and choose \(d_1=1,\ d_2=1+\nu/2\). The ramp equals one at both losses. The two records overlap over half their length, leaving the diagonal entries unchanged and halving the off-diagonal entries. The resulting matrix is positive. The next lemma explains why this works for all spectra, including arbitrarily close levels.

\begin{lem}[Energy lost by the exact bath]\label{lem:midpoint}
Every ground-supported state is stationary. On the full Hilbert space,
\begin{equation}
 \dr_H:=-\gen^*(h)
 =\frac1{s^2}\sum_\ell\int_w^\infty \omega K_{\ell,\omega}^\dagger K_{\ell,\omega}\,\dd\omega
 \succeq 0 .
 \label{eq:midpoint}
\end{equation}
\end{lem}
\pf
All jumps kill \(P\). For two incoming energies \(e_1,e_2\) and a common output \(e'\), the matrix element of the negative adjoint dissipator on \(h\) multiplies the product of jump amplitudes by \((e_1+e_2)/2-e'\). The two record intervals are centered at \(e_i-e'\) and have equal length. Their intersection, when it has positive length, has midpoint \((e_1+e_2)/2-e'\). Integration of \(\omega\) over that intersection therefore gives exactly the required factor. This calculation includes \(e_1\ne e_2\). A nonzero amplitude requires \(d>\nu\), hence \(\omega\ge w\).
\fin

\begin{thm}[Ground-state preparation from any input]\label{thm:prep}
Suppose \(P\) has rank one, the positive gap is at least \(\Delta_*>0\), and
\begin{equation}
                  \dr_H\succeq\gamma h,\qquad \gamma>0 .
 \label{eq:drift}
\end{equation}
For an input \(\rho\) let \(B_0\) bound \(\Trc(h\rho)\) from above. Simulate Eq.~\eqref{eq:bath} for time
\begin{equation}
 T=\gamma^{-1}\log\max\{1,4B_0/(\Delta_*\varepsilon^2)\}
 \label{eq:time}
\end{equation}
to diamond-norm error at most \(\varepsilon/2\). The unconditional output has trace distance at most \(\varepsilon\) from \(P\). For bounded finite-range interactions \(H=\sum_X H_X\), one can take \(B_0=2\sum_X\nm{H_X}=O(N)\) for every input. Under these locality assumptions, for bounded \(s\) and fixed \(d_{\rm loc}\), the gate count and ancillary space are polynomial in \(N,1+T,1/\varepsilon\).
\end{thm}
\pf
With \(\rho_t=\ee^{t\gen}\rho\), the derivative of \(\Trc(h\rho_t)\) is at most \(-\gamma\Trc(h\rho_t)\). Since \(h\succeq\Delta_* Q\), the pure-target trace-distance bound \cite{FvdG} gives
\begin{equation}
 \Dtr(\rho_t,P)\le\sqrt{\Trc(Q\rho_t)}
 \le\sqrt{B_0/\Delta_*}\,\ee^{-\gamma t/2}.
 \label{eq:trace}
\end{equation}
At the time in Eq.~\eqref{eq:time} the ideal error is at most \(\varepsilon/2\). The assumed diamond error changes the output trace distance by at most \(\varepsilon/4\) with our factor-of-two convention. The circuit bound is proved in Sec.~\ref{sec:circuit}.
\fin

\begin{table}[t]
\caption{Certified rates in the clock of Eq.~\eqref{eq:bath}. The first row uses a convenient sufficient side. See Theorem~\ref{thm:sf} for the sharp side and the implicit exchange threshold. The spin-one rows apply for \(n\ge3\).}\label{tab:summary}
\centering
\begin{tabular}{@{}l@{\hspace{0.95em}}l@{\hspace{0.95em}}l@{\hspace{0.95em}}l@{}}
\toprule
Model & Regime & Patch side \(s\) & Certified \(\gamma\)\\
\midrule
Suzuki--Fisher & \(J>0,\ k\ge8J,\ |\lambda|\le\lambda_*(J,k)\) & \(\min(k,n)\) & \(1/4\)\\
Spin one & \(0\le x=y\le7/20\) & \(1\) & \(5.2\times10^{-15}\)\\
Spin one & \(0\le x=y\le1/4\) & \(1\) & \(3.36\times10^{-13}\)\\
Spin one & \(0\le x\le1/5,\ |y|\le x\) & \(1\) & \(2.74\times10^{-12}\)\\
\bottomrule
\end{tabular}
\end{table}

\lead{How to use the algorithm}
For a promised instance, choose the patch side and rate in Table~\ref{tab:summary}. Where several rows apply, the largest certified rate gives the shortest guaranteed time. A smaller admissible Suzuki--Fisher patch uses Eq.~\eqref{eq:sfrate}. Set \(\Delta_*=1\) for Suzuki--Fisher and \(\Delta_*=4\) for spin one at \(n\ge3\). For spin one at \(n=2\), take \(s=2\), \(\Delta_*=3\), and \(\gamma=81/625\). With \(B_0=2\sum_X\nm{H_X}\), run the circuit of Sec.~\ref{sec:circuit} for the time in Eq.~\eqref{eq:time} and return the spins unconditionally. For a compact translation-invariant description we measure size by the number of output spins.

\begin{center}\small
\begin{tabular}{@{}l@{\hspace{0.95em}}l@{}}
\toprule
Symbols & Convention used for both magnets\\
\midrule
\(n,N,s,\ell\)&Side length, number of sites, patch side, and probe label\\
\(H,h,E_0\)&Target Hamiltonian, excess-energy operator, and ground energy\\
\(P,Q,\Pi_e\)&Ground, excited, and full excess-energy-\(e\) projections\\
\(e,e',d\)&Input and output excess energies, and loss \(d=e-e'\)\\
\(w,\nu,\omega\)&Record half-width, full width, and center\\
\(A_\ell,K_{\ell,\omega}\)&Bare Hermitian probe and filtered jump\\
\(\gen,\dr_H,\gamma\)&Generator, operator of energy loss, and certified decay rate\\
\(\Delta_*,B_0,\varepsilon\)&Gap lower bound, initial energy upper bound, and global error target\\
\bottomrule
\end{tabular}
\end{center}

\section{Two frustrated magnets}\label{sec:models}

\subsection{A positive-field Suzuki--Fisher model}

For qubits let \(X_i,Y_i,Z_i\) be Pauli matrices, \(Z_i\ketv0=\ketv0\), and set
\begin{align}
 M&=\sum_i(\id-Z_i)/2,\qquad
 D_{\rm w}=\sum_{ij\in\bonds}(\id-Z_iZ_j)/2,\nonumber\\
 H_\lambda&=M+JD_{\rm w}-\lambda\left(\sum_{ij\ {\rm horizontal}}X_iX_j+
                                     \sum_{ij\ {\rm vertical}}Y_iY_j\right).
 \label{eq:sf}
\end{align}
Here \(M\) counts reversed spins and \(D_{\rm w}\) counts domain walls. Up to a constant the field is \(-\sum_i Z_i/2\). For \(|\lambda|\le J/2\), the longitudinal bond coefficient dominates the transverse norm, also after combining parallel bonds at \(n=2\). Theorem~1 of Ref.~\cite{BGLW} gives uniqueness and \(\Delta\ge1\).

\begin{thm}[Sharp square size at the diagonal endpoint]\label{thm:sf}
Fix \(J>0\), an integer \(k\ge1\), \(m=k^2\), and \(a_{\rm sf}=m-4Jk\). If \(a_{\rm sf}>\nu\), there exists \(0<\lambda_*(J,k)\le J/2\), independent of \(n\), such that for \(s=\min(k,n)\), every \(n\ge2\), and \(|\lambda|\le\lambda_*(J,k)\), Eq.~\eqref{eq:drift} holds with
\begin{equation}
 \gamma=\tfrac23 b\, f(\tau)^3,\quad \tau=\min\{a_{\rm sf},1/8\},\qquad
 b=\begin{cases}
 3/8,&a_{\rm sf}\ge m/2,\\
 \min\{a_{\rm sf}/m,2/k\},&a_{\rm sf}<m/2.
 \end{cases}
 \label{eq:sfrate}
\end{equation}
If \(n>k\) and \(a_{\rm sf}\le\nu\), then at \(\lambda=0\) the all-down state \(\ketv1^{\otimes N}\) is stationary for any bare probes supported individually in translates of the square and filtered by Eq.~\eqref{eq:jumps}.
\end{thm}

Thus the least allowed square side (capped by \(n\) on small lattices) for a size-uniform interval containing zero is
\begin{equation}
 k_{\min}=\big\lfloor 2J+\sqrt{4J^2+\nu}\big\rfloor+1.
 \label{eq:kmin}
\end{equation}
For \(J=1\) the choice \(s=\min(5,n)\) suffices, with rate \(2/15\). For \(0<J<31/128\) a single site suffices. For \(k\ge8J\) Eq.~\eqref{eq:sfrate} gives \(1/4\). The exchange intervals for different choices of \(k\) need not coincide. The square size and the exchange bound concern this bath. In particular, the necessity argument uses \(\lambda=0\).

\subsection{A spin-one antiferromagnet}

In the basis \((\ketv+,\ketv0,\ketv-)\), the spin-one operators are \(S^z=\diag(1,0,-1)\), \(S^+=\sqrt2(\op{+}{0}+\op{0}{-})\), \(S^-=(S^+)^\dagger\), \(S^x=(S^++S^-)/2\), and \(S^y=(S^+-S^-)/(2\ii)\). We write \(S_i^\alpha\) for \(S^\alpha\) acting on site \(i\). With the same couplings along both lattice axes, the Hamiltonian is
\begin{equation}
 H=7\sum_i (S_i^z)^2+\sum_{ij\in\bonds}
       \big(S_i^z S_j^z+x S_i^x S_j^x+y S_i^y S_j^y\big).
 \label{eq:spin}
\end{equation}
We identify the symbols \(+,-\) with the eigenvalues \(+1,-1\). With \(s=1\), Eq.~\eqref{eq:probe} is precisely \(A_{i\sigma}=\op{0}{\sigma}_i+\op{\sigma}{0}_i\) for \(\sigma=\pm1\).

\begin{thm}[Physical single-site cooling, computer-assisted]\label{thm:spin}
For \(n\ge3\) of either parity, Eq.~\eqref{eq:spin} has a unique ground state with gap greater than four throughout the three spin-one rows of Table~\ref{tab:summary}. For each row the stated \(\gamma\) satisfies Eq.~\eqref{eq:drift} on the whole Hilbert space.
\end{thm}

Section~\ref{sec:spinproof} reduces this theorem to a packet estimate proved in Appendixes~\ref{app:vac}--\ref{app:arith}. The next proposition treats the parallel bonds at \(n=2\) separately.

\begin{prop}[Cooling the four-spin torus]\label{prop:fourspins}
At \(n=2\) in the spin-one ranges, the ground state is unique and \(\Delta>3\). The bath with patch side \(s=2\) satisfies Eq.~\eqref{eq:drift} with \(\gamma=81/625\).
\end{prop}
\pf
Write \(H=H_{\rm d}+V\) with \(H_{\rm d}\) diagonal. The energy of \(H_{\rm d}\) off \(\vac\) is at least seven. A single occupied site costs seven, and \(r\ge2\) occupied sites cost at least \(5r\) because each site has degree four counting multiplicities. At fixed \(x\), the transverse bond operator is a convex combination of the endpoints \(y=\pm x\), each of norm \(\sqrt2 x\) by direct diagonalization. Hence \(\nm V\le8\sqrt2(7/20)\). Since \(E_0\le0\) by the vacuum trial state, min--max gives \(\Delta\ge7-\nm V>3\) and uniqueness.

Choose the phase of \(\ketv\Omega\) so that \(\langle\varnothing|\Omega\rangle\ge0\). Set \(Q_{\rm vac}=\id-\proj{\varnothing}\), \(u=Q_{\rm vac}\ketv\Omega\), and \(p=\nm u^2\). Projection of the eigenvalue equation gives
\[
 (H_{\rm d}-E_0\id)u=-Q_{\rm vac}V\ketv\Omega,\qquad
 7\sqrt p\le\nm V,\qquad p\le8/25 .
\]
Thus \(\ketv\Omega=\sqrt{1-p}\vac+u\). Write a unit vector orthogonal to it as \(b'\vac+v\), where \(u,v\perp\vac\). Then \(|b'|\le\nm{Q\vac}=\sqrt p\) and \(\nm v\ge\sqrt{1-p}\). The vector of amplitudes to the ground over all reference-string exchanges has norm at least \(\sqrt{1-p}\nm v-|b'|\sqrt p\ge1-2p\). Keep only the ground output in Eq.~\eqref{eq:midpoint}. At each \(\omega\) apply this estimate to \(\ind_{\{|h-\omega|\le w\}}Q\psi\). The ramp equals one for these transitions and each interval has mean equal to its incoming energy. The four labelled translates cancel the clock factor \(1/4\). Integration gives the rate \((1-2p)^2\ge81/625\).
\fin

\subsection{Frustration and entanglement}\label{sec:frust}

Frustration depends on the specified local terms. In both models put one quarter of each on-site term on each incident bond. Call the resulting two-site terms \(H_{ij}\). At the diagonal point all \(H_{ij}\) are minimized by the reference string.

\begin{prop}\label{prop:ent}
At nonzero transverse exchange in the regimes of Theorems~\ref{thm:sf} and \ref{thm:spin} and Proposition~\ref{prop:fourspins}, \(E_0>\sum_{ij\in\bonds}\min\spec H_{ij}\). The ground vector does not factorize across any nontrivial bipartition of sites.
\end{prop}
\pf
For Eq.~\eqref{eq:sf} the even bond block in the \((00,11)\) basis has diagonal entries \(0,1/2\) and off-diagonal entry \(-\lambda\) or \(+\lambda\) according to direction. Its lower eigenvalue \(1/4-\sqrt{1/16+\lambda^2}\) is negative. The odd block has minimum \(1/4+J-|\lambda|>0\). The bond minimum is simple and entangled.

For Eq.~\eqref{eq:spin}, the diagonal part of the bond costs at least \(7/4\) on the complement of \(00\), and the transverse norm is at most \(|x|+|y|\le7/10\). The latter operator sends \(00\) to
\begin{equation}
 \tfrac{x+y}{2}(\ketv{+-}+\ketv{-+})
 +\tfrac{x-y}{2}(\ketv{++}+\ketv{--}).
\end{equation}
This vector is nonzero. The vacuum has zero expectation but is not an eigenvector, so the minimum is strictly negative. The positive lower bound on the vacuum complement and min--max give simplicity and a nonzero vacuum component. Occupation parity is conserved, so its eigenvector has a nonzero doubly occupied component and no singly occupied component. It is entangled. In both models saturating the sum of bond minima would force every bond marginal to be its pure entangled minimizer. Purity factors that bond from the rest, contradicting the same requirement on a bond sharing exactly one endpoint.

For the stronger statement, the global diagonal part is positive semidefinite. For spin one this follows from \(S_i^z S_j^z\succeq-\big[(S_i^z)^2+(S_j^z)^2\big]/2\). The reference vector has expectation zero and is not an eigenvector, since the excitations on distinct unordered pairs are orthogonal and parallel bonds add. Thus \(E_0<0\), and the total transverse energy is negative. Every bond contributes equally by translation and square symmetry. For Eq.~\eqref{eq:sf} combine the quarter-turn of the square with a spin rotation by \(\pi/2\) about the \(z\) axis. Simplicity implies invariance of \(P\) under these symmetries and under a global spin rotation by \(\pi\) about the \(z\) axis. The latter sets every one-site transverse expectation to zero. A product across any cut would therefore give zero transverse energy on a crossing bond, a contradiction.
\fin

In fact the frustration is extensive. Pair the horizontal and vertical outgoing bonds at each vertex. They share exactly one endpoint even at \(n=2\). Write \(\epsilon_{\rm pair}\) for the minimum of their sum minus the sum of their minima. The preceding marginal argument gives \(\epsilon_{\rm pair}>0\), a three-site constant at fixed nonzero couplings. Each bond occurs in one pair, so
\[
 E_0-\sum_{ij\in\bonds}\min\spec H_{ij}\ \ge\ N\epsilon_{\rm pair}.
\]

\section{A stable criterion for ground-state cooling}\label{sec:criterion}

We now prove a sufficient condition for applying the same algorithm to other Hamiltonians. It is tempting to analyze Eq.~\eqref{eq:midpoint} term by term under a perturbation. The sharp endpoints of the frequency records make that approach problematic. A smaller positive form constructed from smooth filters avoids this difficulty.

\subsection{Smooth tests of a rectangular record}

For \(d\in\mathbb R\) let
\begin{equation}
 v_d(\omega)=\sqrt{\omega/\nu}\,f(d)\ind_{\{|d-\omega|\le w\}},
 \qquad \omega\in[w,\infty).
\end{equation}
These are the amplitude records of the column \(\sqrt{\omega}K_{\ell,\omega}\).

\begin{lem}\label{lem:record}
Fix \(\nu<\tau<R<\infty\). There is a finite orthonormal family \(q_j\) in real \(L^2([w,\infty))\) for which the multipliers \(g_j(d)=\langle q_j,v_d\rangle\) belong to \(C_c^\infty((\nu,\infty))\) and
\begin{equation}
 \sum_j|g_j(d)|^2\ge\tfrac34 f(d)^3d\qquad(\tau\le d\le R).
 \label{eq:record}
\end{equation}
For every target Hamiltonian this same family yields
\begin{equation}
 \dr_H\succeq S_H,\qquad
 S_H=\frac1{s^2}\sum_{\ell,j}
 \fil_{H,g_j}(A_\ell)^\dagger\fil_{H,g_j}(A_\ell).
 \label{eq:smooth}
\end{equation}
\end{lem}
\pf
We first approximate any real \(p\in C_c^\infty((3w,\infty))\) by tests producing smooth multipliers. With integrands extended by zero, put
\begin{equation}
 r_p(d)=\nu^{-1/2}\int_{d-w}^{d+w}\sqrt{\omega}\,p(\omega)\,\dd\omega,\qquad
 (\mathcal T r)(\omega)=-\sqrt{\nu/\omega}\sum_{l\ge0}r'(\omega+w+l\nu).
 \label{eq:boxinv}
\end{equation}
Here \(r\) has one square-integrable weak derivative and compact support in \((\nu,\infty)\). With the upper support fixed, only a bounded number of shifts occur and \(\omega\ge w\), so \(\mathcal T\) is bounded from this fixed-support \(H^1\) space to \(L^2\). Consecutive integrals telescope to give \(r_{\mathcal T r}(d)=r(d)\) when \(d\ge\nu\). Differentiating \(r_p\) and telescoping gives \(\mathcal T r_p=p\). Both identities use \(\nu=2w\).

The product \(fr_p\) is compactly supported above \(\nu\) but can have a kink at \(2\nu\). Mollify it in \(H^1\) to smooth functions \(u_j\) with supports in one compact subinterval of \((\nu,\infty)\). Division by \(f\) there is bounded in \(H^1\) since \(1/f\) is bounded and Lipschitz. Hence \(\mathcal T(u_j/f)\to p\) in \(L^2\). Each test has multiplier exactly \(u_j\), including below the cutoff where both sides vanish. By density this approximation applies to any test supported above \(3w\).

For \(d>\nu\), the portion of the record above \(3w\) occupies a fraction \(f(d)\) of the interval. The mean of \(\omega\) on this upper part is at least \(d\). Thus \(\nm{\ind_{\omega>3w}v_d}^2\ge f(d)^3d\). Approximate the normalized truncated record by an admissible unit test closely enough to exceed the right side of Eq.~\eqref{eq:record} in squared overlap. Continuity of \(v_d\) in \(L^2\) preserves the strict inequality on a neighborhood. Take a finite subcover of \([\tau,R]\) and an orthonormal basis for the span of those tests. Linear combinations preserve smoothness. Projection of the Hilbert-space-valued column \(\sqrt\omega K_{\ell,\omega}\psi\) onto this span is a contraction for every \(\psi\). Summing over labels proves Eq.~\eqref{eq:smooth}.
\fin

\subsection{From classical release to quantum drift}

Let \(H(t)=\sum_X H_X(t)\) be a smooth path. Here \(t\) denotes the path parameter. Assume fixed local dimension, uniformly bounded interaction range, and
\[
  \sup_{n,t,i}\sum_{X\ni i}\bigl(\nm{H_X(t)}+\nm{\partial_t H_X(t)}\bigr)<\infty .
\]
Keep the reference basis and probes fixed along the path. Suppose \(H(0)\) is diagonal in this basis and, uniformly in \(n\),
\begin{equation}
 h(0)\succeq\mu_{\rm cl} M,\qquad
 M=\sum_i(\id-\proj0_i),\qquad h(0)\vac=0,\qquad \mu_{\rm cl}>0 .
\end{equation}
For a basis configuration \(z\), let \(z^{B\to0}\) erase the patch and set \(d_B(z)=H(0)(z)-H(0)(z^{B\to0})\). Suppose there are fixed \(\tau>\nu\) and \(b>0\) satisfying
\begin{equation}
  \frac1{s^2}\sum_{B:\ d_B(z)\ge\tau}d_B(z)\ge b\,h(0)(z)
  \qquad\text{for all }z .
 \label{eq:release}
\end{equation}

\begin{thm}[Stability of a release bound]\label{thm:stable}
Assume the path has a unique ground state and a uniform positive gap on a fixed neighborhood of zero, and that the patch sizes are bounded independently of \(n\). Under Eq.~\eqref{eq:release}, for a possibly shorter size-independent neighborhood,
\begin{equation}
             \dr_{H(t)}\succeq\tfrac23 b\, f(\tau)^3 h(t).
\end{equation}
The implication also holds on fixed-dimensional hypercubic tori with bounded-diameter reference-string patches, a uniformly bounded number of patch labels incident at each site, and uniformly bounded nonnegative weights. Use the same weights in the generator and the release bound, and keep them fixed along the path.
\end{thm}
\pf
Choose \(R>\tau\) larger than every possible classical patch release. Locality and the size bound give a common \(R\). Each \(A_\ell\) is an injective partial permutation of the basis on its nonzero columns. Entrywise loss filtering at the diagonal reference preserves orthogonality of their images, so each squared column operator in \(S_{H(0)}\) is diagonal. Keeping the good erase transitions and using Eqs.~\eqref{eq:record} and \eqref{eq:release} gives
\begin{equation}
 S_{H(0)}\succeq\tfrac34 b f(\tau)^3 h(0).
 \label{eq:start}
\end{equation}
The argument drops individual matrix elements only at the diagonal point. In fact the full record there gives the stronger coefficient \(b f(\tau)^2\) by \(\nm{v_d}^2=d f(d)^2\) for \(d>\nu\). The smooth projection is needed to control the perturbation.

\lead{Uniform locality after transport}
Choose a spectral flow \(U(t)\) with \(U(0)=\id\) and \(P(t)=U(t)P(0)U(t)^\dagger\)~\cite{HW,BMNS,NSY}. We compare observables in the reference frame \(O\mapsto U(t)^\dagger O U(t)\). A direct norm estimate of order \(N|t|\) would give no useful control on states with only a few excitations.

The Fourier kernels of the smooth compact multipliers in Lemma~\ref{lem:record} have moments of every order. Lieb--Robinson bounds~\cite{LR,NSY} give approximations of filtered local terms in balls of radius \(r\) with errors decaying faster than every power of \(1+r\), uniformly in \(n,t\). For real times of modulus at most \(c r\) with \(c\) small, restrict the evolution to the ball. For longer times use twice the norm of the local term times the kernel tail. Finite products retain these bounds.

Theorem~6.3 of Ref.~\cite{NSY} gives transport of the spectral projection. Theorem~6.4 controls the interaction generating the flow, and the Lieb--Robinson bound of Theorem~3.1 there gives the same rapid spatial decay for conjugations. Indeed, balls on the \(D\)-dimensional tori have volume at most \(C(1+r)^D\) uniformly in \(n\). Finite range and the derivative bound give uniform interaction norms for \(H_X\) and \(|X|\partial_t H_X\) with decay function \(\ee^{-r}(1+r)^{-p}\), \(p>D+1\). Choose the spectral cutoff strictly below the common gap. Only finite-volume bounds are used. To compose the two local approximations, truncate the filtered operator at radius \(r/2\) and use the remaining radius for transport. Polynomial support factors preserve rapid decay.

Each transported filtered term tends in norm to its reference value uniformly in \(n\). First truncate its Fourier integral and its support with uniform errors. Continuity on the bounded region follows from the local derivative bound. For the flow, the commutator of its generator with a fixed local observable is uniformly bounded by summability.

\lead{A relative bound}
Every summand of \(S_{H(t)}\) kills the ground. To get the same property for the energy, choose a real even smooth function \(\chi\) supported strictly inside the common gap around zero with \(\chi(0)=1\). Replace each \(H_X(t)\) by \(\fil_{H(t),\chi}(H_X(t))\) minus its ground expectation times the identity. Each centered operator kills \(P(t)\), and their sum is \(h(t)\) since the filter fixes \(H(t)\). Centering costs at most twice the uncentered norm difference after transport.

Index terms by a site near their support, allowing bounded multiplicity. For either sum let \(O_i\) be a transported term minus its reference value. Each difference is Hermitian, kills \(\vac\), has norm at most \(u(t)\to0\), and admits ball approximants with uniform rapidly decreasing errors \(D_r\). A normalized partial trace outside the ball has error at most \(2D_r\). Its column on the ball vacuum has norm at most \(2D_r\) by evaluation on \(\vac\). Sandwich this approximant by \(\id-P_r\), where \(P_r\) projects onto the ball vacuum, and telescope the resulting approximants over radii. Each shell kills the corresponding ball vacuum and has norm at most \(C\min\{u(t),D_{r-1}\}\), with \(Cu(t)\) at the initial radius. For a Hermitian shell \(Z_r=(\id-P_r)Z_r(\id-P_r)\), we have \(\pm Z_r\preceq\nm{Z_r}(\id-P_r)\). Since \(\id-P_r\preceq\sum_{j\ {\rm in\ ball}}(\id-\proj0_j)\), the absolute quadratic-form error after summation is bounded by
\begin{equation}
 C'\left[u(t)+\sum_{r\ge1}(1+r)^2\min\{u(t),D_{r-1}\}\right] M=o(1)M .
\end{equation}
The polynomial counts possible centers covering one site. Its exponent is the spatial dimension in the general statement. Dominated convergence is uniform in \(n\), including radii that wrap a torus.

We have proved \(U^\dagger S_{H(t)}U\succeq S_{H(0)}-u_S M\) and \(U^\dagger h(t)U\preceq h(0)+u_H M\), where \(u_S,u_H\to0\). With \(\gamma=\tfrac23 b f(\tau)^3\), choose the interval so that \(u_S+\gamma u_H\le\mu_{\rm cl} b f(\tau)^3/12\). By Eq.~\eqref{eq:start},
\[
 U^\dagger(S_{H(t)}-\gamma h(t))U
 \succeq \tfrac1{12} b f(\tau)^3 h(0)-(u_S+\gamma u_H)M\succeq0 .
\]
Apply Eq.~\eqref{eq:smooth}. Both spectral flow and the smooth projection enter only in the proof.
\fin

\subsection{Proof of Theorem~\ref{thm:sf}}

First let \(n>k\). Count the effects of erasing each square at \(\lambda=0\). Each site occurs \(m\) times, each edge is internal \(m-k\) times, and either specified endpoint alone is covered \(k\) times. For bits \(z_i,z_j\), the sum of the decreases in wall count for the two one-end resets is \(2\ind_{z_i\ne z_j}-z_i-z_j\). Hence
\begin{equation}
        \sum_B d_B(z)=(m-4Jk)M(z)+J(m+k)D_{\rm w}(z).
 \label{eq:count}
\end{equation}
This identity counts multiplicities also at \(n=2\). If \(a_{\rm sf}\ge m/2\), discarding terms below \(\tau\) reduces the sum by at most \(\tau m M\), since at most \(mM\) patches are nonempty. This leaves at least \(3mM/8+J(m+k)D_{\rm w}\).

For \(a_{\rm sf}<m/2\) we have \(J>k/8\ge\tau\). A fully occupied square releases at least \(a_{\rm sf}\ge\tau\). Every mixed square contains a disagreeing internal edge, so there are at most \((m-k)D_{\rm w}\) such squares. Dropping small releases leaves at least
\begin{equation}
 a_{\rm sf}M+[J(m+k)-\tau(m-k)]D_{\rm w}
 \ \ge\ a_{\rm sf}M+2JkD_{\rm w}.
\end{equation}
Dividing these two estimates by \(m=s^2\) proves Eq.~\eqref{eq:release} for the constants in Eq.~\eqref{eq:sfrate}. When \(n\le k\), whole-square erasure of any nonvacuum configuration releases all its energy, at least one, and the normalization is \(1/N\). Since \(H_0\succeq M\), the gap theorem in Sec.~\ref{sec:models} and Theorem~\ref{thm:stable} give sufficiency.

For necessity start in the all-down configuration when \(n>k\). Even if a bare probe is an arbitrary operator on the patch, each basis string in its output flips some subset \(S\) of that patch. Its loss is \(|S|-J|\partial S|\), where \(\partial S\) counts crossing bonds. Each occupied row and column of \(S\) contributes at least two crossing edges along that row or column because \(k<n\). The row and column counts have product at least \(|S|\), so \(|\partial S|\ge4\sqrt{|S|}\). The convex function \(u^2-4Ju\) on \([0,k]\) takes its maximum at an endpoint. Every loss is at most \(\max(0,a_{\rm sf})\). If \(a_{\rm sf}\le\nu\), all jumps vanish on a state of excess energy \(N\). Its projector is stationary, proving the converse.
\fin

\section{How the spin-one probes find the ground state}\label{sec:spinproof}

A diagonal release calculation gives a neighborhood of the classical point without locating its boundary. To reach the explicit intervals in Theorem~\ref{thm:spin}, we compare the physical probes with auxiliary operators that annihilate the correlated ground state. The proof first controls interference within short packets of incoming energies. A second estimate recovers these packets from the wider windows actually used by the bath.

\subsection{Coordinates and the quantitative estimates}

Use the excitation basis of Eq.~\eqref{eq:spin}. A vector is a direct sum of tensors \(z_S\) on the occupied sites \(S\subseteq\latt\) (spins with nonzero \(S^z\)), with zeros on the complement. Define the lift
\begin{equation}
 L(z)=\sum_S \op{z_S}{0_S}\otimes\id_{S^c}.
 \label{eq:lift}
\end{equation}
The empty term is a scalar multiple of the identity. When the argument is a single tensor \(z_S\), \(L(z_S)\) denotes just its summand. Nonempty lifts commute, and products overlapping on a written site vanish. We use a Kirkwood--Thomas expansion \cite{KT,BDL} in which the unnormalized ground vector is \(\ee^C\vac\), with \(C=\sum_{S\ne\varnothing}L(g_S)\). The construction and the identification as the ground state are part of the proof. Neither \(C\) nor its exponential is an algorithm input.

Let \(\ell=(i,\sigma)\), \(c_\ell=\op{\sigma}{0}_i\), \(a_\ell=c_\ell^\dagger\). The bare probe is \(A_\ell=a_\ell+c_\ell\). Define auxiliary operators
\begin{equation}
 F_\ell=\ee^C a_\ell\ee^{-C},\qquad
 \calQ=\sum_\ell F_\ell^\dagger F_\ell,\qquad
 q(\phi)=\nm{F\phi}=\langle\phi,\calQ\phi\rangle^{1/2}.
 \label{eq:aux}
\end{equation}
Suppressing the label denotes the column in the Hilbert direct sum over \(\ell\). Thus \(\nm{F\phi}^2=\sum_\ell\nm{F_\ell\phi}^2\). For packet center \(u\in\mathbb R\), length \(\ell_{\rm p}\in[0,\delta]\), and a fixed arbitrary input vector \(\psi\), put
\begin{equation}
 \delta=0.0006,\quad
 \phi=\ind_{[u-\ell_{\rm p}/2,u+\ell_{\rm p}/2)}(h)\psi,\qquad
 \dd\mu=\dd u\,\dd \ell_{\rm p}/\delta,\qquad \bar q^2=\int q(\phi)^2\,\dd\mu .
 \label{eq:packet}
\end{equation}
For a column \(Y\), write
\[
 \nw{Y\phi}^2=\int_0^\delta\!\frac{\dd \ell_{\rm p}}{\delta}\int_{\mathbb R}\!\dd u
 \sum_{\ell,e'}\nm{\Pi_{e'}Y_\ell\phi}^2 .
\] We distinguish the packet-center loss \(\xi=u-e'\) from the actual loss \(d=e-e'\). On this direct sum, \(\outI\) multiplies the \(e'\) component by \(\ind_{\mathcal I}(u-e')\), where \(\mathcal I=[0.063,14]\).

\begin{lem}[Spin-one estimates]\label{lem:packet}
The expansion above converges, the resulting eigenvector spans the ground space, and the excitation gap exceeds four for \(n\ge3\) in the following ranges. In each row,
\begin{equation}
 h\preceq C_h\calQ,\qquad
 \nw{\outI A\phi}\ge\eta\,\bar q .
 \label{eq:comparison}
\end{equation}
\begin{center}
\begin{tabular}{@{}l@{\hspace{0.95em}}l@{\hspace{0.95em}}r@{\hspace{0.95em}}r@{}}
\toprule
Case & Couplings & \(C_h\) & \(\eta\)\\
\midrule
\(\mathrm L\) & \(0\le x=y\le7/20\) & 62 & 0.0037\\
\(\mathrm E\) & \(0\le x=y\le1/4\) & 31 & 0.021\\
\(\mathrm U\) & \(0\le x\le1/5,\ |y|\le x\) & 31 & 0.060\\
\bottomrule
\end{tabular}
\end{center}
\end{lem}

Appendix~\ref{app:vac} constructs \(C\) and its local bounds. Appendix~\ref{app:local} gives the common algebra and energy comparison. Appendix~\ref{app:long} proves the estimates for the long equal-exchange interval \(\mathrm L\) by retaining the relative signs of two physical columns. Appendix~\ref{app:short} proves the other two rows by a weighted integral estimate. Appendix~\ref{app:arith} explains how to run \texttt{verify.py}. The three cases use the same generator. The case labels indicate the long equal-exchange interval (L), the shorter equal-exchange interval (E), and the region allowing unequal couplings (U).

\subsection{From spectral packets to the implemented windows}

\par\noindent\textit{Proof of Theorem~\ref{thm:spin}.}\enspace
For each fixed output energy \(e'\), let \(A^f_\ell=\fil_{H,f}(A_\ell)\) and form the vector-valued primitive and its increment
\begin{equation}
 Y(t)=\Pi_{e'}A^f\ind_{(-\infty,t]}(h)\psi,\qquad G(t)=Y(t)-Y(t-\nu).
\end{equation}
The label column is retained. The change of variable \(t=e'+\omega+w\) in Eq.~\eqref{eq:midpoint} expresses \(\langle\psi,\dr_H\psi\rangle\) as the sum over \(e'\) of
\(\int_{e'+\nu}^{\infty}(t-e'-w)\nm{G(t)}^2\,\dd t/\nu\).
For \(0\le r<\nu\), write \(t_j=e'+\nu+r+j\nu\), \(j\ge0\). There are at most \(\lfloor(14+\delta/2)/\nu\rfloor=448\) such points up to \(e'+14+\delta/2\). Since \(Y\) vanishes through \(e'+\nu\),
\[
 Y(t_j)=\sum_{k=0}^jG(t_k),\qquad
 (t_k-e'-w)/\nu=k+1/2+r/\nu .
\]
Thus the matrix taking \((\sqrt{k+1/2}\,G(t_k))_k\) to \((Y(t_j))_j\) has entries \(\ind_{k\le j}/\sqrt{k+1/2}\). Its squared operator norm is at most its squared Hilbert--Schmidt norm, bounded by
\begin{equation}
 \sum_{j=0}^{447}\frac{448-j}{j+1/2}<3171.
 \label{eq:hs}
\end{equation}
Tensoring with the identity on the output space and integrating \(r\) bounds the integral of \(\nm{Y}^2\) up to \(e'+14+\delta/2\) by 3171 times the contribution of \(e'\) to the drift.

Every selected packet has actual loss at least \(0.063-\delta/2>2\nu\), so its ramp is identically one. Its output is the difference of the two primitives at \(u+\ell_{\rm p}/2\) and \(u-\ell_{\rm p}/2\), up to a null set. Squaring costs a factor two, and the two endpoint integrals cost another factor two after translation in \(u\). Integrating residues and lengths therefore yields
\begin{align}
 4\cdot3171\,\langle\psi,\dr_H\psi\rangle
 &\ge\nw{\outI A\phi}^2\ge\eta^2\bar q^2
 \ge \frac{\eta^2}{C_h}\int\langle\phi,h\phi\rangle\,\dd\mu\nonumber\\
 &=\frac{\eta^2\delta}{2C_h}\langle\psi,h\psi\rangle .
 \label{eq:physicalrate}
\end{align}
The comparison with \(h\) was made \emph{inside} each packet. There is no assumption that \(\calQ\) commutes with the packet projection. The mean length \(\delta/2\) enters only in the last equality. Substitution into \(\gamma=\delta\eta^2/(8\cdot3171\,C_h)\) and rounding down gives Table~\ref{tab:summary}. Since \(\psi\) was arbitrary this proves the operator inequality, which applies again at every later time.
\fin

\section{Circuit implementation without resolving energy levels}\label{sec:circuit}

We use real-time filtering and the single-ancilla dilation of Ding, Chen, and Lin~\cite{DCL} (Lemma~3 for the short-time channel). Cleve and Wang~\cite{CW} give a different approach to Lindblad simulation. Here we implement the required unitaries by product formulas~\cite{Trotter}. For the cost of filter design see Elman~\cite{Elman}.

\begin{prop}\label{prop:sim}
For fixed local dimension, bounded interaction range and strength, and bounded \(s\), the map \(\ee^{T\gen}\) has a completely positive trace-preserving circuit of diamond error at most \(\varepsilon_{\rm sim}>0\) with polynomial gate count and ancillary space in \(N,1+T,1/\varepsilon_{\rm sim}\). The construction does not depend on the smallest spacing of distinct Bohr frequencies.
\end{prop}
\pf
We first average over the record, then discretize the time integrals and simulate the resulting finite collection of jumps.

\lead{A continuous time average}
Write \(\tau_t(A)=\ee^{\ii tH}A\ee^{-\ii tH}\). For two losses \(d,d'\), the fractional overlap of their intervals is \((1-|d-d'|/\nu)_+\). Its Fourier density is \(p_\nu(t)=\nu\,\mathrm{sinc}^2(\nu t/2)/(2\pi)\), where \(\mathrm{sinc}(z)=\sin(z)/z\) with value one at zero. The same overlap multiplies the jump and anticommutator terms. Thus
\begin{equation}
 \gen=\frac1{s^2}\sum_\ell\int_{\mathbb R}
        p_\nu(t)\,\diss[\tau_t(A^f_\ell)]\,\dd t .
 \label{eq:timeaverage}
\end{equation}
Indeed \(\Pi_{e'}\tau_t(A^f_\ell)\Pi_e=\ee^{-\ii td}f(d)\Pi_{e'}A_\ell\Pi_e\). Integrating the relative phase \(\ee^{-\ii t(d-d')}\) gives the overlap, including the cross terms of the anticommutator. The identity concerns the channel after discarding all records. It avoids discretizing a discontinuous box at unknown transition energies.

\lead{Discretization in diamond norm}
Choose \(B_{\rm cut}>2\sum_X\nm{H_X}+1\) of order \(N+1\). Extend the ramp to \(g\) by decreasing linearly from one at \(B_{\rm cut}\) to zero at \(B_{\rm cut}+1\), staying zero above. Then \(g=f\) on all losses. In the convention \(g(d)=\int\check g(v)\ee^{\ii vd}\,\dd v\), two integrations by parts, using bounded variation of \(g'\), give
\begin{equation}
 |\check g(v)|\le C_\nu\min\{B_{\rm cut}+1,|v|^{-2}\},\qquad
 A^f_\ell=\int\check g(v)\tau_{-v}(A_\ell)\,\dd v .
\end{equation}
The coefficient mass is \(O_\nu(\sqrt{B_{\rm cut}+1})\). Both this integral and the outer probability law have \(O_\nu(1/R)\) tails past \(|v|,|t|=R\). Replace conjugations on bins of width \(b'\) by midpoint values, with integrated bin weights. The operator error is bounded by \(2b'\nm H\nm{A_\ell}\) times coefficient mass for the inner integral. The analogous estimate for the outer one follows from
\begin{equation}
 \nm{\diss[J_1]-\diss[J_2]}_\diamond
 \le 2(\nm{J_1}+\nm{J_2})\nm{J_1-J_2}.
\end{equation}
The weights are computable by quadrature. Differentiating the Fourier integral gives \(\sup_v|\check g'(v)|=O((B_{\rm cut}+1)^2)\). On each linear piece, for \(|v|\le R\) the loss-variable integrand has derivative \(O_\nu(1+R)\). The density \(p_\nu\) is nonnegative with bounded derivative. These estimates allow inverse-polynomial absolute accuracy per bin by a polynomial number of function evaluations.

There are \(N(d_{\rm loc}^{s^2}-1)\) labels. Write \(L_f\ge1\) for a bound on the inner coefficient mass. Before rounding the weights, the generator error for fixed \(s,d_{\rm loc}\) is
\[
 O_\nu\!\left(N L_f^2 \bigl(R^{-1}+b'\nm H\bigr)\right)
\]
by the preceding Lipschitz bound and \(\nm{\diss[J]}_\diamond\le2\nm J^2\). Thus polynomial \(R,1/b'\) and polynomially many bits suffice to keep the total generator error below \(\varepsilon_{\rm sim}/[3(1+T)]\). Choose nonnegative outer weights. Duhamel's formula and channel contractivity bound the induced evolution error by \(T\) times generator error.

\lead{A trace-preserving time step}
Absorb square roots of the outer weights and the clock factor into discrete jumps \(J_a\). Let \(\Delta t\) be a simulation time step. For each jump couple a blank qubit by \(J_a\otimes\op10+J_a^\dagger\otimes\op01\) for time \(\sqrt{\Delta t}\), then discard it. The two Kraus operators are
\[
 K_{a,0}=\id-\tfrac{\Delta t}{2}J_a^\dagger J_a+
 O((\Delta t)^2\nm{J_a}^4),\qquad
 K_{a,1}=-\ii\sqrt{\Delta t}\,J_a+O((\Delta t)^{3/2}\nm{J_a}^3).
\]
The induced channel is \(\mathrm{Id}+\Delta t\,\diss[J_a]+O((\Delta t)^2\nm{J_a}^4)\) in diamond norm. Composing all jumps per step, the total error is \(O(T\Delta t(\sum_a\nm{J_a}^2)^2)\) for small enough \(\Delta t\). Since the sum is polynomially bounded, a polynomial number of steps suffices to keep this error below \(\varepsilon_{\rm sim}/3\).

Each ancilla Hamiltonian is a weighted sum of conjugates of bare probes tensored with a qubit quadrature. Its total coefficient mass is polynomial. Implement these exponentials by product formulas and ordinary local simulation of \(H\), assigning the last third of the error budget by telescoping the gate errors. Each basic pulse has fixed support before conjugation. A fixed inverse-closed universal gate set adds only polynomial overhead at inverse-polynomial precision \cite{DN}. Nearest-neighbor routing also costs at most polynomial overhead. Every operation is unconditional.
\fin

\lead{Polynomial-time cooling}
For fixed couplings in the stated regimes, \(\gamma\) and \(\Delta_*\) have positive lower bounds independent of \(N\). With \(B_0=O(N)\), Eq.~\eqref{eq:time} gives \(T=O(\log(N/\varepsilon))\). Taking \(\varepsilon_{\rm sim}=\varepsilon/2\) in Proposition~\ref{prop:sim} therefore gives polynomial gate count and ancillary space in \(N\) and \(1/\varepsilon\) for bounded patch size. The number of probe labels grows exponentially with the patch area, so this guarantee need not hold if \(J\) grows with \(N\).

\section{Discussion}\label{sec:discussion}

The two magnets illustrate why the choice of bath belongs in a ground-state preparation theorem. For the Suzuki--Fisher model at zero transverse exchange, the ground state is a known product state. One could prepare it by setting each spin along the field. Yet if \(k^2-4Jk\le\nu\) and \(n>k\), every bath of the form considered in Theorem~\ref{thm:sf} with probes confined to such squares leaves the fully reversed state stationary. The Hamiltonian has a gap of at least one throughout this example. Increasing the patch size past the threshold changes the answer to the cooling problem while leaving the spectrum untouched.

\lead{What frustration changes}
At nonzero transverse exchange, each two-site term in our decomposition has a unique entangled minimizer. Two bonds sharing exactly one endpoint cannot both attain their minima. In fact, the difference between the ground energy and the sum of the bond minima grows at least linearly with \(N\) at fixed nonzero couplings (Proposition~\ref{prop:ent} and the argument following it). A rule that attempts to minimize each bond separately would impose incompatible requirements. The patch restricts the bare probe. Filtering uses the full interacting Hamiltonian and generally spreads the probe's support. This distinction allows a simple local reference basis to be used even when the target is entangled across every cut.

\lead{What the rate proves}
The window identity ensures that interference cannot increase the mean energy. It still allows stationary excited states. The model-specific lower bounds exclude such states and control the decay rate even for coherent superpositions. For Suzuki--Fisher, a count of the energy released by classical patch changes supplies the lower bound, which we transport along a gapped path. For spin one, the quantitative bound comes from controlling interfering transition amplitudes directly. In both cases the estimate applies at every time to the unconditional state, including when the initial register is maximally mixed or orthogonal to the ground state.

The logarithmic bound measures ideal dissipative time in the normalization of Eq.~\eqref{eq:bath}. The polynomial gate bound includes the cost of simulating that evolution. The spin-one rates in Table~\ref{tab:summary} are lower bounds. For example, the rate \(5.2\times10^{-15}\) guarantees a halving of the excess energy within \(1.34\times10^{14}\) time units. The asymptotic scaling alone gives little information about practical runtimes. The Suzuki--Fisher exchange interval has no explicit numerical width in our proof. The spin-one argument does not settle single-site cooling at \(x=y=2/5\) uniformly for \(n\ge3\).

\lead{Generalization}
The classical criterion suggests a concrete question for another lattice model. Can one choose bounded patches so that the accepted moves release a fixed fraction of the energy in every classical configuration after the normalization in Eq.~\eqref{eq:release}? If so, Theorem~\ref{thm:stable} supplies a route to cooling nearby quantum models under its gap and locality hypotheses. Both families studied here are connected to product-state limits. A broader theory would need a way to bound the energy that local probes can remove directly in an interacting phase. Under the other hypotheses of Theorem~\ref{thm:prep}, inverse-polynomial lower bounds on \(\gamma\) and \(\Delta_*\) would still suffice for polynomial-time preparation with bounded patch size.

\lead{Finite temperature}
For inverse temperature \(\beta_{\rm th}\), a Gibbs sampler would target \(\rho_{\beta_{\rm th}}=\ee^{-\beta_{\rm th}H}/\Trc(\ee^{-\beta_{\rm th}H})\). For a sharp lowering component \(A_d\) with \([H,A_d]=-dA_d\), an adjoint channel with reverse-to-forward rate ratio \(\ee^{-\beta_{\rm th}d}\) gives the usual detailed-balance pairing~\cite{Davies}. A finite-width record contains several losses. A single factor \(\ee^{-\beta_{\rm th}\omega}\) generally fails to balance their cross terms. The ramp also removes near-zero transitions that may be needed for ergodicity.

Generators satisfying Kubo--Martin--Schwinger detailed balance offer one possible starting point~\cite{CKG,DLL}. Related approaches include quantum Metropolis sampling and Gibbs samplers for commuting or weakly interacting Hamiltonians~\cite{Metropolis,KB,WeakGibbs}. Even with exact stationarity, uniqueness and a quantitative mixing bound would require separate proofs.

\appendix

\section{Constructing the spin-one eigenvector}\label{app:vac}

All appendixes use the spin convention of Eq.~\eqref{eq:spin} and the packet convention of Eq.~\eqref{eq:packet} on the actual finite torus, \(n\ge3\). Case labels \(\mathrm L,\mathrm E,\mathrm U\) always refer to Lemma~\ref{lem:packet}. Write \(X\) for the upper endpoint of \(x\) in the row being proved. Label the occupied states by \(\sigma=\pm1\). Each transverse bond for \(x>0\) is the convex combination of the two operators \(x(S_i^xS_j^x+\epsilon S_i^yS_j^y)\), \(\epsilon=\pm1\), with weights \((1+\epsilon y/x)/2\). At \(x=0\) it vanishes. At an endpoint the hop moves a spin \(\sigma\) to \(\epsilon\sigma\), and the pair created out of \(00\) is \(x\bellt_\epsilon\), where
\(\bellt_\epsilon=\sum_\sigma\ketv{\sigma,-\epsilon\sigma}\).
We abbreviate \(\bellt=\bellt_{+1}\). Hopping preserves occupied size. Pair creation and annihilation change it by two.

\subsection{Absolute expansions with local norms}

Let \(H_{\rm d}\) be the diagonal part, \(H_{\rm h}\) the diagonal plus all hops, and \(V_\pm\) the pair creation and annihilation parts including their couplings. Here \(V_-=V_+^\dagger\). Introduce a formal parameter \(z_0\) multiplying \(V_++V_-\), keeping hopping fixed. In the spin-one appendixes \(m\) denotes the size of an occupied support. For each such \(S\) put \(m=|S|\), \(e_S=\#\{ij\in\bonds:i,j\in S\}\), \(o_S=4m-2e_S\), and let \(j_i\) be the internal degree of \(i\in S\). Use
\begin{equation}
 |z|_0=\sum_S\nm{z_S},\qquad
 |z|_\bullet=N^{-1}\sum_S |S|\nm{z_S}
             =\sum_{S\ni i}\nm{z_S}\quad\text{for translation-invariant }z .
\end{equation}
The tensor norm on a fixed support is Euclidean. On the size-\(m\) sector let \(\mathsf D\) be the diagonal matrix on supports with \(\mathsf D_{SS}=7m-e_S\), a lower bound for each diagonal block of \(H_{\rm d}\). Let \(\mathsf K\) be the nonnegative matrix that counts allowed one-step hops between supports, each with weight \(X\). The sum of column \(S\) is \(Xo_S\). For \(m>0\) the identity \(m=o_S/4+e_S/2\) gives
\[
 \mathsf D_{SS}-Xo_S\ge5m,\qquad
 \nm{\mathsf K\mathsf D^{-1}}_{1\to1}\le4X/7<1 .
\]
Expanding \(H_{\rm h}^{-1}\) in hops and bounding the norm of every block product gives the entrywise majorant
\[
 (\mathsf D-\mathsf K)^{-1}=\mathsf D^{-1}\sum_{a=0}^{\infty}(\mathsf K\mathsf D^{-1})^a .
\]
Its column sums are at most \(1/(5m)\), by multiplying \(\mathbf 1^{\mathsf T}(\mathsf D-\mathsf K)\ge5m\mathbf 1^{\mathsf T}\) on the right by this nonnegative inverse. At \(m=2\) the two possible lower bounds are \(13-6X\) for adjacent sites and \(14-8X\) otherwise. Throughout the cooling ranges \(X\le7/20\), so the inverse costs at most \(1/(13-6X)\). These bounds apply to sums of absolute path contributions, which permits separate accounting for designated paths below.

Require every nonvacuum coefficient of
\begin{equation}
 \ee^{-C}\big[H_{\rm h}+z_0(V_++V_-)\big]\ee^C\vac
 \label{eq:KT}
\end{equation}
to vanish. Start with \(C(0)=0\). The only term linear in the unknown coefficient at order \(j\ge1\) is \(H_{\rm h}[z_0^j]C(z_0)\vac\), so the inverse above gives a unique recursion. The empty coefficient fixes the eigenvalue. Except for this scalar, each coefficient is supported on even, nonempty sets by occupation parity. Uniqueness of the recursion preserves the translation, lattice and spin-reversal symmetries. At each bond cancel the exponential of all creators disjoint from it. The remaining exponential on the vacuum has four components, indexed by occupation at neither end, at \(i\) alone, at \(j\) alone, or at both. They are \(1,R_i,R_j,\ww\), where \(R_i,R_j\) are the parts writing just one endpoint with its spin index exposed, \(T_{ij}\) writes both, and
\begin{equation}
                      \ww=T_{ij}+R_i R_j .
 \label{eq:edgecolumn}
\end{equation}
Products concatenate disjoint exterior tensors and vanish on overlapping writes. The left exponential has grades \(1,-R_i,-R_j,-T_{ij}+R_iR_j\). These identities follow by nilpotence and account for all factors. The linear part of the diagonal and hopping terms has already been inverted. Their remaining terms are a longitudinal interaction joining two exclusive ends and blocked hops from two creators sharing the same endpoint, both missing the destination. We call an individual support term of \(C\) a word. For a longitudinal join the cost per bond is at most the product of the two one-end masses. The two possible hop directions cost at most \(2X\) times that product bound. This also follows by subtracting the independent one-word actions before multiplying the two endpoint columns.

All budget sums below include absolute values order by order in \(z_0\). There are two bonds per site. The factor \(m\) in the anchored norm cancels the inverse denominator \(5m\). Define
\begin{equation}
 z_X=\sqrt2 X,\qquad J_0=(2+4X)/5,\qquad A_0=2z_X/5,\qquad
 \ell_0=z_X/13 .
\end{equation}
The first-order pair has anchored mass bounded by any \(p>4z_X/(13-6X)\). Reserve \(\ell_0\) for each of the four incident direct pairs. For each such pair there are six first hops, each followed by the two-particle inverse. This partition of the majorant uses
\[
 4\ell_0\bigl(1+6X/(13-6X)\bigr)=4z_X/(13-6X).
\] The allocation remains valid for equal-sign pairs, whose direct denominator is 15. When a designated group is excluded from a budget, we exclude its allocated upper bound from a sum in which that amount was reserved. This never requires a lower bound on an actual coefficient at small \(x\).

\subsection{Connected four-site term for equal exchange}\label{app:collision}

For \(y=x\), write \(V_+=xV_+^{(1)}\), let \(p^{(2)}=-H_{\rm h}^{-1}V_+^{(1)}\vac\) in the two-particle sector, and put \(C^{(2)}=L(p^{(2)})\). The first coefficient in Eq.~\eqref{eq:KT} is \(x C^{(2)}\). At order two the only nonvacuum coefficient of \(C\vac\) is \(x^2 z^{(4)}\), where
\begin{equation}
 z^{(4)}=-H_{\rm h}^{-1}\mathcal S,\qquad
 \mathcal S=\tfrac12[[H_{\rm h},C^{(2)}],C^{(2)}]\vac
 =H_{\rm h}(C^{(2)})^2\vac/2+V_+^{(1)}p^{(2)}.
 \label{eq:collision}
\end{equation}
The commutator cancels the independent-pair contribution before we take a norm. In the equal case each pair amplitude \(p_r\) for either opposite-sign assignment at displacement \(r\ne0\) satisfies
\((14-\ind_{r\sim0})p_r+2x\sum_{e\sim0}p_{r+e}=-\ind_{r\sim0}\), with \(p_0=0\).
The factor two counts moving either end.

Here are reproducible details of the bound on Eq.~\eqref{eq:collision}. In an output on four distinct sites, choose an internal bond \(ij\) and denote the other sites by \(k,l\). Write \(p_{ij}=p_{j-i}\) and put
\[
 a_1=p_{ik}p_{jl},\qquad a_2=p_{il}p_{jk},\qquad
 a_3=x(p_{ik}p_{il}+p_{jk}p_{jl}).
\]
For equal signs at \(i,j\) the contribution to \(\mathcal S\) is \(a_1+a_2-2a_3\). On unequal signs it is \(-a_1-a_3\) or \(-a_2-a_3\), choosing the cross pairing with opposite signs in each pair. Indeed, expand the unordered pair partitions in \((C^{(2)})^2/2\). The two pair equations cancel the on-site terms, internal pair energies and hops into vacant sites. A remaining interpair edge contributes its sign product. An independent hop blocked by the other pair enters with a minus sign. These are precisely the two products in \(a_3\). Sum over the bonds before taking norms.

For \(X_0=3/4\) let \(z_j=X_0^j[x^j]z^{(4)}\), and similarly \(\mathcal S_j\). Compute
\(H_{\rm d}z_j=-\mathcal S_j-X_0 V_{\rm hop}^{(1)}z_{j-1}\), \(z_{-1}=0\), with \(H_{\rm h}=H_{\rm d}+x V_{\rm hop}^{(1)}\). The bounds on \(|z_j|_\bullet\) for \(j=0,\ldots,6\), followed by a bound on the total remaining tail, are
\begin{equation}
 (b_0^{(4)},\ldots,b_7^{(4)})=
 10^{-6}(32070,45352,50208,33444,22573,12830,7416,31000).
 \label{eq:fourbounds}
\end{equation}
For clarity, these numbers follow from a finite rational recurrence plus a geometric estimate. Two initial pair edges and a joining edge, together with the \(j\) hops, form a connected history with at most \(j+3\) edges. A blocked hop already joins the pair histories. Vacated sites are retained in this count. Rooting at an output site puts the entire history through degree six in a radius-nine ball. For \(n>2\cdot9+1\) this ball lifts to the square lattice with neither identifications nor extra adjacencies. Thus testing \(3\le n\le20\) covers all sides for these coefficients, including the diagonal weight on the last coefficient.

The program stores one representative of each translation orbit of a signed configuration. If its translation stabilizer has order \(s_{\rm orb}\), the stored coefficient, apart from the common denominator, is the coefficient per configuration divided by \(s_{\rm orb}\). Indeed, summing over all \(N\) translations repeats each configuration \(s_{\rm orb}\) times. For each of the four possible roots the program adds \(s_{\rm orb}\) times the squared stored coefficient to the corresponding unsigned support, retaining repeated roots. Each distinct anchored signed configuration then contributes its full squared coefficient. The square root is taken only after summing over signs.

\lead{Uniform tail bound} At \(X_0=3/4\) we use only the diagonal floor \(7m-e_S\ge5m\) and the hop ratio \(X_0 o_S/(7m-e_S)\le4X_0/7\). The bound on the difference of these costs in the cooling ranges is not needed here. For all later orders the norm of \(X_0 V_{\rm hop}^{(1)} H_{\rm d}^{-1}\) is at most \(\theta_0=4X_0/7\) by the same column count. Pair cost at degree \(j\) is bounded by \(P_*\theta_0^j\), \(P_*=4\sqrt2/13\). One longitudinal join and two blocked hops, two bonds per site and four output sites give
\begin{align}
 |\mathcal S_j|_\bullet
 &\le8P_*^2[(j+1)\theta_0^j+2X_0j\theta_0^{j-1}],\nonumber\\
 \sum_{j>6}|z_j|_\bullet
 &\le\frac{\theta_0|H_{\rm d}z_6|_\bullet+\sum_{j>6}|\mathcal S_j|_\bullet}{20(1-\theta_0)}.
\end{align}
The second estimate follows by iterating the recurrence for \(H_{\rm d}z_j\) and using the floor 20. The verification uses the common upper bounds in Eq.~\eqref{eq:fourbounds} for every side. The last coefficient pays for the entire tail at \(X_0\), so for \(0\le X\le X_0\) its contribution scales at most as \((X/X_0)^7\). Thus
\begin{equation}
 U_4=X^2\sum_{j=0}^7 b_j^{(4)}(4X/3)^j
 \label{eq:U4}
\end{equation}
bounds the full anchored mass at order two. In particular \(U_4<0.00370\) for \(X=1/4\). No cooling statement at \(X_0\) is used.

\subsection{Vacuum estimates for cases E and U}\label{app:vacshort}

For a weight \(z=1,2\), let \(A_z^{\rm vac}\) bound the anchored mass with each size \(m\) weighted by \(z^{m/2}\). Put \(r=A_1^{\rm vac}\) and let \(h_2\) bound the anchored mass with extra weight \(m-2\). We use the following upper bounds. The last column reserves part of each direct-pair allowance for the edge estimates below.
\begin{center}
\begin{tabular}{@{}l@{\hspace{0.95em}}r@{\hspace{0.95em}}r@{\hspace{0.95em}}r@{\hspace{0.95em}}r@{\hspace{0.95em}}r@{\hspace{0.95em}}r@{}}
\toprule
Case & \(X\) & \(p\) & \(r\) & \(A_2^{\rm vac}\) & \(h_2\) & \(\ell_{\rm d}\)\\
\midrule
\(\mathrm E\)&.25&.122976&.1328&.2859&.0200&.0270\\
\(\mathrm U\)&.20&.09588&.1045&.2271&.0177&.0217\\
\bottomrule
\end{tabular}
\end{center}
In this paragraph put \(A=A_z^{\rm vac}\), \(P_z=pz\), and \(\chi_{\rm E}=1\) in case E and zero in case U. The scalar tests are
\begin{equation}
 A>P_z+\chi_{\rm E}\,0.00370z^2+
 J_0(A^2-\chi_{\rm E}P_z^2)
 +\frac{A_0}{z}\left[A-P_z+A^2(1+A)^2\right].
 \label{eq:shortvac}
\end{equation}
To verify the annihilation term, let \(B,U\) be shared and exclusive one-end masses at one edge, with \(B+U\le A\). Equation~\eqref{eq:edgecolumn} and its inverse give the product
\((B+U^2)(1+2U+B+U^2)=B+(B+U)^2+2(B+U)U^2+U^4\).
The first pair in the linear term contributes only a scalar. The weight loses one power of \(z\). In E the first-first join is already covered by Eq.~\eqref{eq:U4}. In U it is retained. Written in terms of the remainder after the designated orders, the majorants are polynomials with nonnegative coefficients. Every join takes two positive orders and annihilation adds one power of \(z_0\). Induction on truncated orders in Eq.~\eqref{eq:KT} proves convergence. The slack in Eq.~\eqref{eq:shortvac} exceeds \(1.8\times10^{-5}\) for all four tests. The first pair has been allocated \(2p\) in the \(z=2\) estimate, so the remaining orders have weighted mass at most \(A_2^{\rm vac}-2p\). Since \(m-2\le2^{m/2}/2\) on even sizes \(m\ge4\), \(h_2>(A_2^{\rm vac}-2p)/2\) suffices.

On an edge the exclusive coefficient sum is bounded by \(a=r-\ell_{\rm d}\) since \(\ell_{\rm d}<\ell_0\). The shared mass is at most \(b_c=(r+h_2)/4\), because the sum over the four neighbors counts a support at most \(m-1\) times and square symmetry makes the four contributions equal. Let \(\rho\) bound the operator norm of the exclusive creator with its exposed sign stacked. Use \(\rho=a\) in U and \(\rho=r-2\ell_{\rm d}\) in E. For E the other three direct neighbors have fixed-sign creation norm at most two by row and column counts. Summing the two signs in squares gives cost at most \(2\ell_0\) for these three terms. Hence \(\ww\) has operator bound \(b_o=b_c+\rho^2\) and coefficient bound \(b_c+a^2\).

\subsection{Vacuum estimates for case L}\label{app:vaclong}

Now \(X=7/20\). Reserve \(p\) for the first pair including all hops, \(r_{\rm add}\) for subsequent size-two terms, \(r_4\) for sizes at least four, and \(t_4\) for their anchored mass weighted by \((m-2)/2\). Use
\begin{equation}
 (p,r_{\rm add},r_4,t_4)=(.1816422,.0060046,.0154969,.0213664),\quad
 r_2=p+r_{\rm add},\quad r=r_2+r_4,\quad h_2=2t_4 .
 \label{eq:Lmass}
\end{equation}
Set \(a_p=p-\ell_0,\ a=r-\ell_0\), and
\begin{align}
 B_0^{\rm vac}&=U_4+J_0(r_{\rm add}+r_4)(2a_p+r_{\rm add}+r_4),&
 C_3&=a^2(3r-a)/2,\nonumber\\
 b_*&=[A_0(1+3r_2/4)-2J_0a_p]_+ .
\end{align}
The strict majorants, with minimum slack greater than \(9.1\times10^{-8}\) including the first-pair test, are
\begin{align}
 r_{\rm add}&>\frac{4z_X}{13-6X}(23r_2^2/32+r_4/2),\nonumber\\
 r_4&>B_0^{\rm vac}+A_0[(5r_2/4+r_4)r_4+C_3+a^4/2]+b_*r_4,\nonumber\\
 t_4&>B_0^{\rm vac}+2J_0a t_4+
 A_0[(5r_2/4+2r_4+3ra+2a^3)t_4+C_3+a^4]+b_*t_4 .
 \label{eq:Lvac}
\end{align}
Here are the additional counting details. The series is real and invariant under spin reversal. Each term has zero charge with respect to \(S_{\rm tot}^z=\sum_i S_i^z\). A vacuum tensor meeting a specified end has reduced sign matrix \(\nm{g_S}^2\id/2\), since the two partial tensors have different exterior charge and equal norm. Contracting two such ends with the normalized opposite-sign pair therefore costs half the product of their norms. Disjointness of exterior writes is required for a nonzero product.

Write \(b_h,t_h\) for the actual shared higher mass and its weighted mass at a fixed edge. Removing the designated first-first contribution, the join of exclusive terms costs at most
\(J_0(r_{\rm add}+r_4-b_h)(2a_p+r_{\rm add}+r_4-b_h)\).
This saves at least \(2J_0 a_p b_h\) in the displayed budget. The weight of a join is one plus the input weights, so the extra cost is at most \(2J_0 a(t_4-t_h)\).

For annihilation with \(B+U\le r,\ U\le a\), the improved product is
\begin{equation}
 (B+U^2/2)(1+2U+B+U^2)
 =B+(B+U)^2-U^2/2+U^3+3BU^2/2+U^4/2 .
\end{equation}

Only a shared four-site word in the linear term or two pairs in the quadratic term can leave size two. Four sites span at most four edges, including on side three where any triangle fills a line and an extra vertex meets it at most once. Square symmetry bounds the shared four-site mass by half its anchored mass. At least three quarters of the pair mass is exclusive to a specified edge. Thus the pair-pair cost is at most \([1-(3/4)^2/2]r_2^2\). 

The remaining quadratic contribution costs at most \((5r_2/4+r_4)r_4+3r_2 b_h/4\), by subtracting the exclusive cross term. Its extra weight costs at most \((5r_2/4+2r_4)t_4+3r_2t_h/4\). Combine the linear and shared terms with the join savings to get \(b_*\). 

The cubic term costs at most \(C_3\), with each partial derivative bounded by \(3ra\). The quartic costs at most \(a^4/2\) with derivative bounded by \(2a^3\). Their output weights have one and two extra units, respectively. These counts give Eq.~\eqref{eq:Lvac}. As in Eq.~\eqref{eq:shortvac}, use lower orders on the right and retain separate budgets for the direct and higher terms. All estimates apply to truncated absolute series. The finite nilpotent algebra permits substitution of the convergent series into Eq.~\eqref{eq:KT} at \(z_0=1\).

For later use introduce
\begin{align}
 p_{\rm hop}&=24\ell_0 X/14,\qquad
 b_{\rm nn}=r_2/4-p_{\rm hop}/6-\ell_0,\qquad
 b_c=\ell_0+b_{\rm nn}+\min(r_4,t_4/2),\nonumber\\
 \rho'&=r-4\ell_0-p_{\rm hop}\left(1-\frac{2\sqrt6/4+1/\sqrt2}{3}\right),\qquad \rho=\sqrt3\ell_0+\rho',\qquad b_o=b_c+\rho^2 .
 \label{eq:Ledge}
\end{align}
Here \(b_c\) bounds the shared coefficient mass and \(b_{\rm nn}\) the nondirect nearest-pair budget. Allocate \(1/14\) at each first-hop destination. The remaining absolute inverse column costs at most \(1/(13-6X)-1/14\), since the zero-hop term of the nonnegative majorant is \(1/\mathsf D_{SS}\ge1/14\). Of the 24 anchored first-hop paths, 16 land on diagonals and eight at axial distance two. The axial destinations can coincide in pairs at side four or become nearest neighbors at side three. The diagonal group always misses nearest bonds. This accounts for the subtraction \(p_{\rm hop}/6\) per nearest bond. For the shared higher mass the four-site fraction is at most one half, and sizes at least six have weight at least two.

For a fixed sign the sum of elementary creators on \(m_0\) sites has squared norm at most \(\max_j j(m_0+1-j)\), because each row at output occupation \(j\) has at most \(j\) predecessors and each associated input has at most \(m_0+1-j\) destinations. Relative to the full allowances this gives \(\sqrt6/4\) on the diagonals and at most \(1/\sqrt2\) on the axial group, including multiplicities. Omitting a forbidden end preserves the estimates. For the three remaining direct bonds the two signs together cost at most \(\sqrt3\ell_0\). Indeed with \(J_\sigma=\sum c_{j\sigma}\) on these sites the row sums of \(\sum_\sigma J_\sigma^\dagger J_\sigma\) at occupation \(j\) are \((3-j)(2+j)\le6\), and the direct amplitude is \(-x/13\). Only the stacked bound is used for these three bonds. The other terms admit \(\rho'\) also for the square sum of the two partial operator norms.

\section{Common operator estimates for spin one}\label{app:local}

For now let \(E\) be the eigenvalue constructed in Appendix~\ref{app:vac}. Until we identify it as \(E_0\), use \(H-E\id\) in the similarity
\(\hh=\ee^{-C}(H-E\id)\ee^C\). Although \(\hh\) need not be Hermitian, it has real spectrum by similarity. All commutators below are insensitive to this scalar shift. The operator \(\res\) subtracts the lift whose action on \(\ee^C\vac\) matches the action of its argument. Define
\begin{align}
 \res(Y)&=Y-L(\ee^{-C}Y\ee^C\vac),&
 \err(z)&=[H,L(z)]-L(\hh z)=\res([H,L(z)]),\nonumber\\
 D_\ell&=\res(a_\ell),&
 \eta_\ell^{(1)}&=c_\ell\vac,\qquad v_\ell^-=\ee^{-C}a_\ell\ee^C\vac,\nonumber\\
 V_\ell&=\eta_\ell^{(1)}+v_\ell^-,&
 R^-&=\res([H,a]+7a),\qquad R^+=\err(\eta^{(1)}).
 \label{eq:commoncolumns}
\end{align}
These definitions apply componentwise to arrays. In particular \(\res(Y)\ee^C\vac=0\) because \(L(z)\vac=z\) and \([C,L(z)]=0\). A spectator creator factors on the left through \(\res\) because all lifts commute. In particular \(\res\) kills pure lifts. Direct substitution gives
\begin{equation}
 A=D+L(V),\qquad [H,D]+7D=R^- -\err(v^-).
 \label{eq:delete}
\end{equation}
For the second identity \(([H,D]+7D)\ee^C\vac=0\), so applying \(\res\) to the left side leaves it unchanged.

\subsection{Deletion and vacancy coordinates}

Factor out the part of \(C\) disjoint from \(i\) and denote the remainder by \(C_i=\sum_\alpha c_{i\alpha} C_{i\alpha}\), where \(C_{i\alpha}\) acts off \(i\). For any vector \(\phi\) write
\[
 u_{i\sigma}=(\brav{\sigma}_i-C_{i\sigma}\brav0_i)\phi,\qquad
 L(v^-_{i\sigma})=C_{i\sigma}-\sum_\alpha c_{i\alpha}C_{i\alpha}C_{i\sigma}.
\]
Indeed \(F_{i\sigma}=(\id+C_i)a_{i\sigma}(\id-C_i)\). Its vacant output is \(u_{i\sigma}\), and its occupied row \(\alpha\) is \(C_{i\alpha}u_{i\sigma}\). The corresponding rows of \(D_{i\sigma}\) are \(u_{i\sigma}\) and \(-C_{i\sigma}u_{i\alpha}\). Thus \(D_i=\mathcal U_i F_i\), with a unitary that is the identity on the vacant row and interchanges output and label with a minus sign on the occupied rows. In particular \(\nm{D\phi}=q(\phi)\).

Use bond grades \(00,i,j,ij\), indicating the occupied ends. For a bond \(ij\) put
\[
 s_i=\phi_i-R_i\phi_{00},\qquad
 s_j=\phi_j-R_j\phi_{00},\qquad
 z_{ij}=\phi_{ij}-\ww\phi_{00},\qquad y_i=z_{ij}-R_i s_j.
\]
The vacant and occupied neighbor components of \(u_i\) are \((s_i,y_i)\). Subscripts on these coordinates refer to the current bond. Let the norm over directed edges be the square sum with each orientation once. Each center occurs four times. Writing \(q=q(\phi)\), the bound \(\sum_i\nm{u_i}^2\le q^2\) follows by keeping only the vacant rows of \(F\phi\). Choose \(v=\nm{s_i}_{\rm dir}/(2q)\) if \(q>0\) and \(v=0\) otherwise. Then
\begin{align}
 \nm{s_i}_{\rm dir}=2qv,\quad
 \nm{y_i}_{\rm dir}\le 2q\sqrt{1-v^2},\qquad
 d_v=\frac{\sqrt{1-v^2}+\rho v}{\sqrt2},\nonumber\\
 \max\{\nm{z_{ij}}_{\rm edge},
 \nm{z_{ij}-R_i s_j-R_j s_i}_{\rm edge}\}\le 2q d_v .
 \label{eq:vacancy}
\end{align}
The last two quantities are undirected. Add \(R_i s_j\) or subtract \(R_j s_i\) in the directed rows, then divide by \(\sqrt2\). These inequalities also hold in the integrated norm with \(q\) replaced by \(\bar q\) and \(v\) defined by the ratio of the integrated norms. In particular this \(v\) is common to all packets. If the denominator vanishes all displayed rows vanish.

\subsection{One bond, two types of estimates}\label{app:bond}

For an endpoint \(\epsilon=\pm1\), let \(H^{\rm int}_{ij}=S_i^z S_j^z+x(S_i^x S_j^x+\epsilon S_i^y S_j^y)\). Subtract the empty-input writes from the oriented commutators,
\begin{equation}
 T^+_{i\sigma}=[H^{\rm int}_{ij},c_{i\sigma}]-x c_{j,\epsilon\sigma},
 \qquad T^-_{i\sigma}=[H^{\rm int}_{ij},a_{i\sigma}]+x c_{j,-\epsilon\sigma}.
 \label{eq:T}
\end{equation}
The subtractions vanish under \(\res\). Thus summing the residuals over the four incident bonds gives \(R^\pm\). For intermediate \(y\) take the stated convex combination at the actual vacuum coordinates. The only possible blocks of \(T^\pm\), by occupied size, are
\(\llzero:1\to0,\ \mm:1\to2,\ \bb:2\to1\). A superscript \(+\) or \(-\) identifies the commutator, and we omit it when a formula applies to both.
Write \(\bb_i,\bb_j\) for the two occupied output restrictions. With \(R=(R_i,R_j)\) and \(s_{ij}=(s_i,s_j)\), the lift subtracted by \(\res\) has coefficients
\begin{equation}
 t_0=\llzero R,\qquad t_1=\bb\ww-t_0 R,\qquad
 t_2=\mm R-t_0\ww-t_{1i}R_j-t_{1j}R_i .
 \label{eq:matching}
\end{equation}
This follows by matching its action on \((1,R_i,R_j,\ww)\) successively in the three grades. As a result the actual residual rows are
\begin{equation}
 \llzero s_{ij},\qquad \bb z_{ij}-t_0s_{ij},\qquad
 \mm s_{ij}-t_0z_{ij}-t_{1i}s_j-t_{1j}s_i .
 \label{eq:rows}
\end{equation}

Stack both signs and both orientations on an undirected edge. Matrix multiplication of Eq.~\eqref{eq:T} gives
\begin{align}
 \llzero^\dagger\llzero&=x^2\id,\qquad
 (\bb^+)^\dagger\bb^{+}=4x^2\proj{\bellt_\epsilon},\qquad
 (\bb^-)^\dagger\bb^{-}=2(1+x^2)\id,\nonumber\\
 (\mm^+)^\dagger\mm^{+}&=(2+6x^2)\id-2\epsilon x\,\mathsf S_\epsilon^{\rm hop},
 &(\mm^-)^\dagger\mm^{-}&=6x^2\id .
 \label{eq:gram}
\end{align}
Here \(\mathsf S_\epsilon^{\rm hop}\) interchanges the ends and sends sign \(\sigma\) to \(\epsilon\sigma\). Each occupied output restriction of \(\bb\) has half its full Gram. For verification the supplementary program forms the two bond matrices in the nine-state basis, testing the polynomial identities at \(x=0,\pm1\). These three values suffice since the entries of the Grams are quadratic.

Use the abbreviations
\begin{align}
 B_+=2z_X,\quad B_-=\sqrt{2(1+X^2)},\quad
 M_+=\sqrt{2+2X+6X^2},\quad M_-=\sqrt6 X,\quad R_0=\sqrt2\rho,\nonumber\\
 J_1(v)=XR_0v,\qquad
 J_2(B,v)=XR_0d_v+(B b_o+XR_0^2)v,\nonumber\\
 G_\pm(v)=\sqrt{(Xv)^2+(B_\pm d_v+J_1(v))^2+
                         (M_\pm v+J_2(B_\pm,v))^2}.
 \label{eq:Gbound}
\end{align}
The stacked residuals in Eq.~\eqref{eq:rows} cost at most \(2qG_\pm(v)\) over directed edges. In fact \(\nm{t_0}\le XR_0\) and \(\nm{t_{1i}},\nm{t_{1j}}\le B_\pm b_o/\sqrt2+XR_0\rho\). The two assignments act on distinct vectors. Cauchy--Schwarz on the two inputs gives \(B_\pm b_o+XR_0^2\). Taking the Euclidean norm of the three grade estimates gives Eq.~\eqref{eq:Gbound}. These bounds use operator norms before any frequency selection.

Two other formulas will be useful. For \(z_S\) a unit tensor on a marked support \(S\), write \(b_S=\brav{\bellt_\epsilon}z_S\) on an internal edge, leaving its spectator indices in place. In the coefficient column
\(\hh z_S=\ee^{-C}[H,L(z_S)]\ee^C\vac\),
the internal transverse terms divided by \(x\) are
\begin{equation}
 b_S,\quad -b_S R,\quad
 -z_S\brav{\bellt_\epsilon}\ww-b_ST_{ij}+b_SR_iR_j .
 \label{eq:internalcoef}
\end{equation}
The corresponding nonzero physical residual rows of \(\err(z_S)\) divided by \(x\) are
\begin{equation}
 -b_Ss_{ij},\qquad
 -z_S\brav{\bellt_\epsilon}z_{ij}
 -b_S(z_{ij}-R_i s_j-R_j s_i).
 \label{eq:internalres}
\end{equation}
Here tensor products with the spectator creators are understood. To see the signs, the internal transverse commutator is \(x(b_S\proj{00}-\op{z_S}{\bellt_\epsilon})\) with spectator vacuum bras. Multiplication by the inverse vacuum column gives Eq.~\eqref{eq:internalcoef}, and vacuum subtraction gives Eq.~\eqref{eq:internalres}. The longitudinal term on an internal edge is a pure lift. On an external incidence, expose the spin of the mark in \(z_S\), multiply the one-site creation commutator by the spectator lift and apply Eq.~\eqref{eq:matching} or \eqref{eq:rows}. The free hop is a pure lift as well.

\lead{Translations and the physical norm}
We apply \(\err\) to families obtained by translating a column for a fixed origin and reversing the spin for its other label. They are covariant under square symmetries fixing the origin. Decompose a column into support tensors. In the equal case decompose also by total charge, adding different charge bounds in norm. Let \(\mathcal G\) be the eight point symmetries of a square. Reindexing all supports by \(g\in\mathcal G\) preserves the full column at the origin. We may therefore average squared norms over \(g\) with the input vector fixed, then use the triangle inequality over supports in this enlarged direct sum. For a fixed marked directed edge \(b\) and any scalar function \(F_{\rm edge}\) of directed edges,
\[
 \frac18\sum_{g\in\mathcal G}\sum_{a\in\latt} F_{\rm edge}(a+gb)
 =\frac14\sum_{\text{directed }b'} F_{\rm edge}(b').
\]
Each of the four directions occurs twice, and translations cover all origins. For undirected edges the factor is \(1/2\). The count retains multiplicities even for supports with stabilizers. The two sign labels cancel the \(1/2\) in the internal case. Equations~\eqref{eq:vacancy} and \eqref{eq:internalres} give an internal cost per unit tensor of
\begin{equation}
 q I(v),\qquad I(v)=2z_X\sqrt{v^2+4d_v^2}.
 \label{eq:internalcost}
\end{equation}
For an external incidence write \(z_S=\sum_\sigma\ketv{\sigma}z_\sigma\). The partial spectator lifts have a common input projection onto their vacuum. At fixed charge their outputs are orthogonal for distinct \(\sigma\), and for each \(\sigma\) the squared partial norms across the two reversed labels sum to one. Thus one external incidence costs \(qG_+(v)\) per unit tensor. In case U use Cauchy--Schwarz over sign, with the two labels costing \(\sqrt2 qG_+(v)\). These estimates also hold for a sum of edges at the same mark when the spectator lift is kept common. They make no charge assumption on the physical input.

\subsection{An auxiliary comparison with physical energy}\label{app:energy}

The recursion determines an eigenvector. The coefficient estimates below show it is the unique ground vector. We now show how to compare its auxiliary defect \(\calQ\) with \(h\) once that identification is made. Write
\[
 r\ge\sum_{S\ni i}\nm{g_S},\qquad h_2\ge\sum_{S\ni i}(|S|-2)\nm{g_S},\qquad
 u_*=(1+2r)(r+h_2),\quad b_{\rm aux}=r+r^2
\]
where \(b_{\rm aux}\) bounds the local correction. Set
\begin{equation}
 \kappa=1-2u_*(u_*+2b_{\rm aux}),\qquad \auxg=\sum_\ell\diss[F_\ell] .
 \label{eq:kappa}
\end{equation}
One may also use \(1-2[(1+2r)(2r+h_2)]^2\) for \(\kappa\). The following argument explains the role of commutativity of the auxiliary operators.
Since the \(F_\ell\) commute,
\begin{equation}
 -\auxg^*\calQ=\sum_{\ell,j} F_\ell^\dagger[F_\ell,F_j^\dagger] F_j
                 \succeq\kappa\calQ .
 \label{eq:schur}
\end{equation}
For the inequality, the same-site contribution is \(\calQ_i^{\,2}\) with \(\calQ_i=\sum_\sigma F_{i\sigma}^\dagger F_{i\sigma}\), since \(F_{i\sigma}F_{i\alpha}=0\). To see \(\calQ_i^2\succeq \calQ_i\), write \(D_{\rm c}=(C_{i\alpha})_\alpha\), \(W_{\rm c}=\binom{\id}{D_{\rm c}}\), \(T_{\rm c}=(-D_{\rm c},\id)\), and let \(J_\sigma\) select excited component \(\sigma\). Then \(F_{i\sigma}=W_{\rm c}J_\sigma T_{\rm c}\), \(T_{\rm c}T_{\rm c}^\dagger\succeq\id\), and \(\calQ_i=T_{\rm c}^\dagger B_{\rm c}T_{\rm c}\) with \(B_{\rm c}=\sum_\sigma J_\sigma^\dagger W_{\rm c}^\dagger W_{\rm c}J_\sigma\succeq\id\). Consequently \(\calQ_i^2\succeq T_{\rm c}^\dagger B_{\rm c}^2T_{\rm c}\succeq\calQ_i\).

Off site the commutator is that of \(F_{i\sigma}-a_{i\sigma}\) and \((F_{j\alpha}-a_{j\alpha})^\dagger\), because the off-site factors of each correction contain only creators, whose adjoints commute with all annihilators. Expand the correction as \([C_i,a_{i\sigma}]-C_i a_{i\sigma} C_i\). For an anchored term on \(S\), its column norm over \(\sigma\) costs at most \(\nm{g_S}\) for the linear term and \(\nm{g_S}\nm{g_T}\) for a quadratic term on \(S\cup T\). This follows by the same two-grade multiplication, using \(\sum_\sigma J_\sigma^\dagger J_\sigma=\id\). With these nonnegative weights \(b_i(S)\), their sum at a fixed site is at most \(b_{\rm aux}\) and their sum weighted by \(|S|-1\) at most \(u_*\). Two intersecting terms have commutator block norm at most \(2 b_i(S)b_j(T)\). One ordering is a column times a row. In the other ordering use Cauchy--Schwarz on \(\sum_{\sigma,\alpha}\langle B_{j\alpha}x_\sigma,B_{i\sigma}y_\alpha\rangle\) for the individual corrections \(B\). Disjoint terms commute.

Let the actual weight sums be \(d_*,u'\) with weights \(1,|S|-1\). By translation the incidence sum, counting shared sites at fixed \(i\), is \((d_*+u')^2\). The same-site part is at least \(d_*^2\). The row and column sums off site are therefore at most \(2u_*(2b_{\rm aux}+u_*)\). Alternatively using all incidences gives the second bound after Eq.~\eqref{eq:kappa}. The Schur inequality proves Eq.~\eqref{eq:schur}.

The joint kernel is \(\ee^C\operatorname{span}\{\vac\}\). On an eigenvector of \(\calQ\) of positive eigenvalue \(b'\), the left side of Eq.~\eqref{eq:schur} has expectation at most \((b')^2\) by dropping the positive gain term from \(\calQ^2-\sum_jF_j^\dagger\calQ F_j\), so \(\calQ\succeq\kappa Q\) for \(\kappa>0\). If \(\nm{[h,F]\phi}\le C_F q(\phi)\), real pairing with \(F\phi\) gives \(-\auxg^*h\preceq C_F\calQ\). Integrate along \(\ee^{t\auxg}\), where the defect decays at rate \(\kappa\) and the energy tends to zero at each finite volume. This proves
\begin{equation}
                         h\preceq (C_F/\kappa)\calQ .
 \label{eq:energycomp}
\end{equation}
The signed swap \(\mathcal U_i\) commutes with the on-site field. Its commutator with \(h\) costs at most \(8(1+z_X)\) from the four incident bonds in two orders. Thus a bound on \([h,D]+7D\) in units of \(q\) gives \(C_F\) by adding \(7+8(1+z_X)\). The auxiliary evolution is used only in this proof.

\subsection{Packet calculus}\label{app:calculus}

With \(b'=u-\ell_{\rm p}/2\), for any absolutely continuous scalar function \(g\) on \([-\delta/2,\delta/2]\), the fundamental theorem of calculus on each spectral component gives
\begin{equation}
 g(h-u)\phi=g(\ell_{\rm p}/2)\phi-
 \int_0^{\ell_{\rm p}} g'(t-\ell_{\rm p}/2)\ind_{[b',b'+t)}(h)\psi\,\dd t .
 \label{eq:subpacket}
\end{equation}
Apply any fixed operator column \(Y\), translate the center variable for the subpacket, and use the \(L^2\) norm bound \(\delta\) for integration over \(0\le t\le \ell_{\rm p}\le\delta\). Indeed, the new center is \(u+(t-\ell_{\rm p})/2\), so the translation preserves the norm in \(u\). Cauchy--Schwarz in \(t\) followed by integration in \(\ell_{\rm p}\) gives the bound. Relative to \(\nw{Y\phi}\) this bounds the norms for \(g(r')=r',\ee^{-tr'},r'\ee^{-tr'}\), \(t\ge0\), respectively by
\begin{equation}
 \delta_1=3\delta/2,\qquad \ee^{\delta t},\qquad \delta_1\ee^{\delta t}.
 \label{eq:tilt}
\end{equation}
Indeed the exponential costs at most \(1+t\delta\ee^{t\delta/2}\le\ee^{t\delta}\) by \(2\sinh(a/2)\ge a\) for \(a\ge0\). The last multiplier costs at most \(\delta(3/2+t\delta/2)\ee^{t\delta/2}\).

For odd-support coefficients \(z(t)=\ee^{-t\hh}z\), differentiating
\(\ee^{t(h-u)}L(z(t))\ee^{-t(h-u)}\phi\)
replaces the lift by \(\err(z(t))\). Whenever the coefficient decay below holds, the boundary at infinity vanishes for \(\xi\in\mathcal I\). At fixed volume the norm of the lift is bounded by the coefficient sum and the right-hand tilt grows at most as \(\ee^{t\delta/2}\). Consequently
\begin{equation}
 \Pi_{e'}L(z)\phi
 =-\int_0^\infty \ee^{-t\xi}\Pi_{e'}\err(z(t))\ee^{-t(h-u)}\phi\,\dd t
 \quad(\xi\in\mathcal I).
 \label{eq:propagate}
\end{equation}
Equation~\eqref{eq:tilt} applies to the whole fixed column \(\err(z(t))\) for each \(t\). This allows us to use the vacancy fraction of the original packets without assuming it is unchanged by the tilt.

\section{The long equal-exchange interval}\label{app:long}

In this appendix \(X=7/20\), \(0\le x=y\le X\). We prove the L row of Lemma~\ref{lem:packet}. The main step is to bound the deletion and creation commutators jointly on the same vector. The resulting form is tested on five sites. We bound all omitted terms on the full physical Hilbert space. For orientation, the proof uses the following chain of estimates.
\begin{center}
\begin{tabular}{@{}ll@{}}
\toprule
Estimate & Role in the argument\\
\midrule
\eqref{eq:starlmi}, \eqref{eq:omitted} & Joint bound for the two physical commutators\\
\eqref{eq:decay}, \eqref{eq:physcost} & Gap and control of residuals from each support\\
\eqref{eq:singleton}, \eqref{eq:flow} & Exact singleton terms and bounds on higher terms\\
\eqref{eq:jointlower}, \eqref{eq:jointcost} & Lower bound for the selected probe amplitude\\
\bottomrule
\end{tabular}
\end{center}

\subsection{Two columns on a star}

Insert \(z_{ij}=y_i+R_i s_j\) in Eq.~\eqref{eq:rows} and expand \(t_1\) \emph{before} estimating the last grade. The three rows become
\begin{equation}
 \llzero s_{ij},\quad
 \bb y_i+\bb R_i s_j-t_0s_{ij},\quad
 \mm s_{ij}-t_0 y_i-(\bb_i\ww)s_j-(\bb_j\ww)s_i+t_0R_j s_i .
 \label{eq:starrows}
\end{equation}
In particular the two \(t_0R_i s_j\) terms cancel. Let \(R_i^0\) collect the three direct pairs incident at \(i\) other than \(ij\), and \(\ww^0=-(x/13)\bellt\). Keep \(\llzero s_{ij},\bb y_i,\mm s_{ij}\), and also
\(\bb R_i^0 s_j,-(\bb_i\ww^0)s_j,-(\bb_j\ww^0)s_i\).
Sum the four incident edges for each center, obtaining columns \(D_*,E_*\) for the minus and plus signs of Eq.~\eqref{eq:T}.

The local variables are one vector \(u_i\) with two center labels on the four neighbors and four vectors \(s_j\) each with two signs on the other three neighbors. For edge \(ij\), the \(j\)-vacant and occupied parts of \(u_i\) supply \(s_i,y_i\). Treat these inputs as independent even though the physical vectors are correlated. The ensuing inequality then holds on every allowed input. This gives dimension \(2\cdot3^4+4\cdot2\cdot3^3=378\). On this space use forms
\[
 Q_*=\nm{u_i}^2,\qquad
 V_*=\sum_{j\sim i}\nm{\ind_{j=0}u_i}^2-\sum_{j\sim i}\nm{s_j}^2 .
\]
Here \(\ind_{j=0}\) projects onto vacancy at \(j\). Set
\[
 \beta=.42,\quad j_*=4.615,\quad e_*=6.015,\quad \pi_-=3.762,\quad\pi_+=8.195 .
\]
The following are inequalities of quadratic forms on the entire enlarged space,
\begin{equation}
 D_*^\dagger D_*+\beta E_*^\dagger E_*
 \preceq j_*^2 Q_*-\pi_- V_*,
 \qquad
 E_*^\dagger E_*\preceq e_*^2 Q_*-\pi_+ V_* .
 \label{eq:starlmi}
\end{equation}

We specify the finite test. Signed basis inputs below have \(t,y'\in\{+1,-1\}\), and \(\ketv{i,t}\) means \(i\) occupied with \(j\) vacant. The nonzero oriented actions, prior to direct-pair insertions, are
\begin{align}
 \llzero^-\ketv{j,t}&=-x\delta_{\sigma t}\ketv{00},&
 \llzero^+\ketv{j,t}&=x\delta_{\sigma,-t}\ketv{00},\nonumber\\
 \mm^-\ketv{i,t}&=x(\delta_{\sigma t}\bellt+\ketv{t,-\sigma}),&
 \mm^+\ketv{i,t}&=-x(\ketv{\sigma,t}+\ketv{t,\sigma}),\nonumber\\
 \mm^+\ketv{j,t}&=\sigma t\ketv{\sigma,t},&
 \bb^+\ketv{t,y'}&=-x\delta_{t,-y'}\ketv{i,\sigma},\nonumber\\
 \bb^-\ketv{t,y'}&=\delta_{\sigma t}(-\sigma y'\ketv{j,y'}+x\ketv{i,y'}).
 \label{eq:actions}
\end{align}
The retained maps are quadratic in \(x\). Treat \(x\) and \(x^2\) as independent entries. Evaluate the maps at \((0,0)\), \((X/2,0)\), and \((X,X^2)\) before forming the Gram matrices. For \(a'=x/X\) the actual maps are the convex combination with weights \((1-a')^2,2a'(1-a'),(a')^2\). Convexity of squared norm proves the continuum statement. The six rational matrices obtained by subtracting each left side from its right side have positive pivots after positive denominator clearing and fraction-free symmetric elimination \cite{Bareiss}. The script \texttt{verify.py} performs this test. Tensoring by the identity permits unrestricted exterior indices. After substitution of the physical rows, edge reversal gives
\[
 \sum_i V_*=\sum_i\sum_{j\sim i}(\nm{s_i}^2-\nm{s_j}^2)=0,\qquad
 \sum_i Q_*=\sum_i\nm{u_i}^2\le q^2 .
\]
Thus \(\nm{D_*\phi}^2+\beta\nm{E_*\phi}^2\le j_*^2 q^2\) for the stacked physical columns, even when \(\phi\) is entangled with the exterior.

Let \(v'= \sqrt{1-v^2}\), \(b'=b_o-\ell_0\). The omitted parts, in units \(2q\) on directed edges, have bounds for single output at \(j\), single at \(i\), and double output,
\begin{align}
 r_-(v)&=\big((\rho'+X\rho)v,\ X(\rho'+\rho)v,\
 X\rho v'+[(1+X)b'+X\rho^2]v\big),\nonumber\\
 r_+(v)&=\big(X\rho v,\ (z_X\rho'+X\rho)v,\
 X\rho v'+[2Xb'+X\rho^2]v\big).
 \label{eq:rest}
\end{align}
In fact \(t_0\) costs \(X\rho\). In the minus column of \(\bb(R_i-R_i^0)s_j\), the field and exchange cost \(\rho',X\rho'\) at orthogonal ends. The plus contraction costs \(z_X\rho'\) by the square sum of the two partial norms. On \(\ww-\ww^0\) the two minus restrictions cost \(X b',b'\), and only the center restriction occurs for plus, costing \(2X b'\). The last product in Eq.~\eqref{eq:starrows} costs \(X\rho^2\). Combining four edges by Cauchy--Schwarz gives
\begin{equation}
 e_\pm=4\sup_{0\le v\le1}\nm{r_\pm(v)},\qquad
 \nm{(\negc-D_*)\phi}\le e_-q,\quad
 \nm{(\posc-E_*)\phi}\le e_+q,\qquad H_*=e_*+e_+.
 \label{eq:omitted}
\end{equation}
All these estimates hold under direct integration. In particular \(\nm{\posc\phi}\le H_*q\).

\subsection{Decay of coefficient columns and the gap}\label{app:coefficient}

For internal degree \(j=0,\ldots,4\), set \(a_j=a-\min(j,3)\ell_0\), \(l_j=a-\max(j-1,0)\ell_0\), and
\begin{align}
 U_j={}&a+\sqrt3 X a_j+(1+a)z_X(b_c-\ell_0+a_j a/2)
          +z_X(a_j+a+b_c-\ell_0+a_j a)a/2,\nonumber\\
 J_j={}&U_j+z_Xa/2,\qquad
 J'_j=z_X[1+2l_j+2(b_c-\ell_0)+3l_j^2/2],\nonumber\\
 c_j={}&7-(4-j)(X+J_j)-j(1+J'_j)/2 .
 \label{eq:costL}
\end{align}
The vacuum line is invariant under \(\hh\) by Eq.~\eqref{eq:KT}. For \(z(t)=\ee^{-t\hh}z\) on the quotient by that line,
\begin{equation}
 \partial_t^+\sum_{S\ne\varnothing}\nm{z_S(t)}
 \le-\sum_{S\ne\varnothing}\sum_{i\in S} c_{j_i}\nm{z_S(t)} .
 \label{eq:decay}
\end{equation}
Here the upper right derivative is bounded by the real directional derivative in a nonzero row and by the entering norm at a zero row. The column estimates proving this assertion follow.

\lead{External incidence}
Mark \(i\) in the input tensor, with \(j\) internal neighbors. All other written sites are spectators. Products overlapping these spectators are zero. This removes \(j\) direct pairs from the exclusive budget at the marked end, giving \(a_j\), while the other end costs at most \(a\). The free hop costs \(X\). The remaining coefficients are \(t_0,t_1,t_2\) of Eq.~\eqref{eq:matching} for the plus commutator. The last row is
\[
 t_2=\mm R-t_0(T_{ij'}-R_iR_{j'})-(\bb_i\ww)R_{j'},
\]
where \(j'\) denotes the unmarked site. The reduced sign density of a neutral vacuum tensor bounds \(t_0\) by \(z_X a/2\). The exchange in \(\mm\) costs \(\sqrt3 X a_j\). Indeed \(\id+\mathrm{Swap}\) has squared norm three on a unit product with one exposed sign density \(\id/2\), allowing entanglement of the marked spin with spectators.

Keep the direct tensor \(\ww^0\) signed. In \(t_1\) it gives \(+\zeta\id\), \(\zeta=2x^2/13\), which can be discarded in a lower bound. In \(t_2\) its two occurrences combine with the longitudinal term on a right-end tensor into
\(S_i^z S_{j'}^z-\zeta(\id-P_{\bellt})\), \(P_{\bellt}=\proj{\bellt}/2\) on occupied signs. The squared cost on that product is
\((1-\zeta)^2/2+(1+\zeta)^2/4+1/4\le1\).
This follows by splitting parallel signs and the symmetric and antisymmetric opposite-sign vectors. The remaining \(\bb\ww\) costs \(z_X(b_c-\ell_0+a_j a/2)\) by the split contraction. It occurs alone and with \(R_{j'}\). The other products of \(t_0\) cost its bound times \(a_j+a+b_c-\ell_0+a_j a\). These are the terms in \(J_j\).

\lead{Internal incidence}
In Eq.~\eqref{eq:internalcoef} the direct-pair terms give the positive diagonal \(\zeta(\id+P_{\bellt})\). Discard it. The two remaining shared terms cost \(2\sqrt2(b_c-\ell_0)\) before multiplication by \(x\). The split products cost at most \(3\sqrt2\,l_{j_i}l_{j_{i'}}/2\) on the edge \(ii'\), because one contraction has the factor \(1/2\) and the other has factor one. The marked opposite end already excludes one direct pair. Average the two squares to charge half the corresponding \(J'_j\) at each end. The longitudinal contribution is at least \(-1\) per edge. This proves Eq.~\eqref{eq:decay}. No coefficient estimate divides by a physical state amplitude.

The five values of \(c_j\) are greater than \(4.247,4.168,4.082,3.985,3.874\), respectively. The vacuum line is invariant, and the quotient semigroup decays at rate at least \(\min(c_0,2\min_j c_j)>4.24\) since any nonsingleton has at least two sites. Finite-volume similarity to a Hermitian operator identifies \(E=E_0\), proves simplicity and gives this lower gap bound. Indeed the quotient eigenvalues are the energy differences from \(E\), with one copy of zero removed. The decay excludes both a second zero and any negative difference. No uniform condition number of \(\ee^C\) is used.

\subsection{Physical costs and propagation}

Let \(C_e=\sup_v G_+(v)\), \(I_e=\sup_v I(v)\). For coefficient families as specified after Eq.~\eqref{eq:internalres}, define
\begin{align}
 P_j^{\rm res}&=(H_*,\sqrt{H_*^2/2+C_e^2},2C_e,C_e,0)_j+j I_e/2,\nonumber\\
 \nm{\err(z)\phi}&\le q\sum_S\sum_{i\in S}P_{j_i}^{\rm res}\nm{z_S}.
 \label{eq:physcost}
\end{align}
Here and below, the right side is computed for one sign at the origin. Distinct charge families are estimated separately and their bounds added. An internal edge costs \(I_e\). Four external edges at a mark use \(\posc\) and Eq.~\eqref{eq:omitted}. For three external edges, with \(X_j'\) the four oriented residuals at that center, the average over the missing neighbor gives
\[
 \tfrac14\sum_r\nm{\textstyle\sum_{j\ne r}X_j'}^2
  =\tfrac12\nm{\textstyle\sum_jX_j'}^2+\tfrac14\sum_j\nm{X_j'}^2.
\]
Use the individual costs for one or two edges. This proves Eq.~\eqref{eq:physcost} including all translated labels.

Let \(P_1^{\rm coeff}\) select singleton coefficients. Introduce two real symmetric matrices on the probe labels by
\begin{equation}
 v^-=\matG\eta^{(1)}+v_h,\qquad
 \hh\eta^{(1)}=\matS\eta^{(1)}+z_h,\qquad
 P_1^{\rm coeff}v_h=P_1^{\rm coeff}z_h=0 .
 \label{eq:label}
\end{equation}
Let \(\mathsf A\) be site adjacency, \(\mathsf F\) flip the sign label, and \(\mathsf P_{\rm pair}\) be the site matrix of the actual opposite-sign pair amplitudes of \(C\), zero on the diagonal. Site matrices act as the identity on the sign index. Denote the nearest coefficient by \(p_{\rm nn}\). Then
\begin{equation}
 \matG=\mathsf P_{\rm pair}\mathsf F,\qquad
 \matS=7\id+x\mathsf A+x\mathsf A\mathsf P_{\rm pair}-12x p_{\rm nn}\id .
 \label{eq:singleton}
\end{equation}
Indeed \(t_0\) on singletons is the convolution \(x\mathsf A\mathsf P_{\rm pair}\) with the four missing returns subtracted, and \(\bb\ww\) gives the remaining \(-8x p_{\rm nn}\id\). Translation invariance makes the site matrices convolutions on the abelian torus. Reversal makes their kernels even, and the sign flip commutes with the site matrices. Thus \(\matG,\matS\) are real symmetric and commute. Their action is on labels only. The pair row sum and the remainder \(b_{\rm nn}\) in Eq.~\eqref{eq:Ledge} give
\begin{align}
 \nm{\matG}&\le g=r_2/\sqrt2,\qquad
 \matS\succeq s_0\id,\qquad
 s_0=7-4X+12X^2/13-z_X(12b_{\rm nn}+2r_2),\nonumber\\
 |z_h|_0&\le K_*=4[U_0+z_X r_4/2-z_X b_{\rm nn}].
 \label{eq:singbounds}
\end{align}
In the first line \(7-4x+12x^2/13\) is decreasing. In the second the nonsingleton \(t_0\) uses only higher words, and the remaining single-pair part of \(\bb\ww\) was already counted in \(\matS\).

For \(v_h\) the linear term comes from sizes at least four in the formula for \(L(v^-)\) in Appendix~\ref{app:local}. In the product of two words through the center, overlapping exterior supports vanish. Otherwise group the two orders. For the output center sign equal to the deleted sign the two writes coincide, while for the opposite sign they have orthogonal exterior charges. Using the equal partial norms, the squared factor of the grouped product is \(1+1/2\), hence the cost per ordered product is \(\chi_p=\sqrt{3/8}\). Repeated direct bonds vanish. Put
\begin{align}
 b_0^-&=r_4/\sqrt2+\chi_p(r^2-4\ell_0^2),\nonumber\\
 b_1^-&=(r_4+2t_4)/\sqrt2+
       \chi_p[3(r^2-4\ell_0^2)+4rt_4],\qquad
 b_2^-=8\chi_p\ell_0(r-\ell_0),\nonumber\\
 \iota&=\max_{1\le j\le4}\frac{2(P_j^{\rm res}-H_*)}{j}<0,\qquad
 T_*=H_*b_1^-+\iota b_2^- .
 \label{eq:vh}
\end{align}
The first two numbers bound the unweighted and size-weighted sums, since the output sizes are \(m-1\) and \(m+m'-1\). Each support costs at most \(H_*m+\iota e_S\). In the product budget the portions with zero, one and two direct factors have weights \((r-4\ell_0)^2,8\ell_0(r-4\ell_0),12\ell_0^2\). Each direct factor supplies an internal edge. Paying each group at its nonnegative reduced price gives \(\nm{\err(v_h)\phi}\le T_* q\). In particular the credit counts \(8\ell_0(r-4\ell_0)+24\ell_0^2=8\ell_0(r-\ell_0)\) direct factors in these allocated groups. It uses no lower bound on an actual coefficient.

For the positive-loss integration define
\begin{align}
 C_0&=\max_j\frac{P_j^{\rm res}}{c_j-\delta},\qquad
 \theta=\min_{1\le j\le4}\frac{2[C_0(c_j-\delta)-P_j^{\rm res}]}{7j},
 \qquad W_S=C_0-\theta e_S/m .
 \label{eq:ws}
\end{align}
The finite tests give \(0\le2\theta<C_0\). For any odd family as above,
\begin{equation}
 \nw{\outI L(z)\phi}\le\bar q\sum_S W_S\nm{z_S}.
 \label{eq:flow}
\end{equation}
For a proof differentiate \(\ee^{\delta t}\sum_S W_S\nm{z_S(t)}\) as in Eq.~\eqref{eq:decay}. Use the actual weight on the diagonal floor \(7m-e_S\) and at most \(C_0\) on all outgoing costs, discarding the positive diagonal credits first. Relative to the constant weight \(C_0\), the loss in decay is at most \(7\theta e_S\), and the tilt costs at most \(C_0\delta m\). By definition, \(C_0(c_j-\delta)-P_j^{\rm res}\ge7\theta j/2\) for every \(j\), including \(j=0\). Since \(\sum_{i\in S}j_i=2e_S\), the negative derivative dominates \(\ee^{\delta t}\sum_S\sum_{i\in S}P_{j_i}^{\rm res}\nm{z_S(t)}\). Integrate and apply Eqs.~\eqref{eq:tilt}, \eqref{eq:propagate}, and \eqref{eq:physcost}. The same proof with input \((h-u)\phi\) costs an extra \(\delta_1\). All returns to singleton coefficients are included.

For \(z_h\) the three direct field and three direct exchange contributions per orientation in \(\mm R\), with the signed field correction grouped as above, have size three and at least two internal edges. The twelve ordered distinct direct products in \(v_h\) do also. Charging the reserved amounts at \(C_0-2\theta/3\), and the rest at \(C_0\), gives respective upper bounds in Eq.~\eqref{eq:flow}, in units of \(\bar q\),
\begin{equation}
 K_0=C_0K_*-8\theta\ell_0(1+\sqrt3 X),\qquad
 V_0=C_0b_0^--8\theta\ell_0^2\chi_p .
 \label{eq:discount}
\end{equation}

\subsection{A joint inequality on the same coherent input}

Write
\begin{align}
 X_1&=R^-\phi-\err(v_h)\phi+D(h-u)\phi,\qquad Y=R^+\phi,\nonumber\\
 Z'&=L(z_h)\phi+L(\eta^{(1)})(h-u)\phi,\qquad U'=L(v_h)\phi .
\end{align}
In the next equations every column is projected onto the same output \(e'\), with \(\Pi_{e'}\) suppressed. Only the output energy is resolved. Thus Eqs.~\eqref{eq:delete} and \eqref{eq:label} give
\begin{align}
 X_1&=(7-\xi)D\phi+\matG Y,\qquad
 Y+Z'=-(\xi+\matS)L(\eta^{(1)})\phi,\nonumber\\
 A\phi&=D\phi+(\id+\matG)L(\eta^{(1)})\phi+U'.
 \label{eq:twoeq}
\end{align}
For example, the projected commutator with \(h\) is \(-\xi\) times the projected column minus that column applied to \((h-u)\phi\). The term \(\matG Y\) is essential for the cancellation.

Take \(M_*=6.796\), \(b_M=M_*/\sqrt\beta\). The scalar tests are
\begin{equation}
 M_*^2(1+g^2/\beta)<6.937^2,\quad
 M_*^2(1+1/\beta)<(7+s_0)^2,\quad
 (1+g)^2<1+\beta .
 \label{eq:twotest}
\end{equation}
Work in a common eigenbasis of the two label matrices, writing \(G',S'\) for their eigenvalues. On \(\mathcal I\) put \(a_\xi=(\xi+S')/(1+G')>0\). Define the auxiliary output
\begin{equation}
 Y_1=\begin{cases}
 Y,&\xi\notin\mathcal I,\\
 Y+(1+G')Z'-(\xi+S')U',&\xi\in\mathcal I,\ a_\xi\le b_M,\\
 (b_M/a_\xi)(Y+Z'-a_\xi U'),&\xi\in\mathcal I,\ a_\xi>b_M .
 \end{cases}
\end{equation}
Outside the interval \(X_1-G'Y_1=(7-\xi)D\phi\), with \(|7-\xi|\ge6.937\). In the second region \(X_1+Y_1=(7+S')D\phi-(\xi+S')A\phi\). Multiply by \(M_* /(7+S')\). The norm of the resulting row on \((X_1,\sqrt\beta Y_1)\) is at most one by Eq.~\eqref{eq:twotest}, and the coefficient on \(A\phi\) is at most \((1+g)b_M/\sqrt{1+1/\beta}\le M_*\). In the last region \(Y_1=b_M(D-A)\phi\), so \(\sqrt\beta Y_1=M_*(D-A)\phi\). The three contractions act on an orthogonal direct sum. The triangle inequality and \(\nw{D\phi}=\bar q\) yield
\begin{equation}
 M_*\bar q\le\nw{(X_1,\sqrt\beta Y_1)}+M_*\nw{\outI A\phi}.
 \label{eq:jointlower}
\end{equation}

Only a contraction acts on \(Y\) in \(Y_1\), and the additional coefficients on \(Z',U'\) are bounded by \(1+g,(1+g)b_M\). By Eqs.~\eqref{eq:flow} and \eqref{eq:discount} these additional terms cost at most \(\Delta_{\rm col}\bar q\), where
\begin{align}
 \Delta_{\rm col}&=(1+g)(K_0+\delta_1 C_0+b_M V_0),\nonumber\\
 B_{\rm tot}&=j_*+\sqrt{(T_*+e_-)^2+\beta(\Delta_{\rm col}+e_+)^2}+\delta_1 .
 \label{eq:jointcost}
\end{align}
Apply Eq.~\eqref{eq:starlmi} to the retained joint column with the same contraction on \(E_*\). Add the errors from Eqs.~\eqref{eq:omitted} and \eqref{eq:vh} in their respective coordinates and apply Eq.~\eqref{eq:tilt} to \(D(h-u)\phi\). This gives \(\nw{(X_1,\sqrt\beta Y_1)}\le B_{\rm tot}\bar q\).

For reproducibility, the right sides under the suprema in Eqs.~\eqref{eq:Gbound}, \eqref{eq:internalcost}, and \eqref{eq:omitted} are norms of two-column matrices on \((v,\sqrt{1-v^2})\). Their coefficients are nonnegative. For Gram entries \(a',b',d'\) the squared maximum is \((a'+d'+\sqrt{(a'-d')^2+4b'^2})/2\). The resulting outward bounds are
\begin{center}
\begin{tabular}{@{}r@{\hspace{0.95em}}r@{\hspace{0.95em}}r@{\hspace{0.95em}}r@{\hspace{0.95em}}r@{\hspace{0.95em}}r@{\hspace{0.95em}}r@{}}
\toprule
\(e_-\)&\(e_+\)&\(C_e\)&\(I_e\)&\(T_*\)&\(K_0\)&\(V_0\)\\
\midrule
.424841&.301509&1.968494&1.416072&.709155&1.726570&.047876\\
\bottomrule
\end{tabular}
\end{center}
Using the rational enclosures before rounding them for display gives \(B_{\rm tot}<6.77075<6.796(1-.0037)\). This proves the claimed packet amplitude by Eq.~\eqref{eq:jointlower}. Finally Eq.~\eqref{eq:delete} and the signed swap give
\[
 C_F\le7+j_*+e_-+gH_*+T_*+8(1+z_X)<26,\qquad
 \kappa>.4228 .
\]
Thus Eq.~\eqref{eq:energycomp} gives \(C_h=62\). This proves the L row.

\section{The shorter intervals E and U}\label{app:short}

The two shorter intervals permit a scalar estimate for the creation amplitude. The point is to suppress this amplitude on the part of the spectrum where deletion is large. We vary the suppression with the single parameter \(v\) of Eq.~\eqref{eq:vacancy}, which is fixed by the entire collection of packets.

\subsection{Coefficient decay and the cost of a physical column}

Use the allowances in Appendix~\ref{app:vacshort}, including \(a=r-\ell_{\rm d}\), \(b_c=(r+h_2)/4\), \(b_o=b_c+\rho^2\), and set \(b_{\rm col}=b_c+a^2\). Set \((\lambda_1,\lambda_2)=(1/\sqrt2,\sqrt3)\) in E and \((1,2)\) in U. Put
\[
 t_a=X\lambda_1a,\qquad t_b=z_X b_{\rm col},\qquad t_m=a(1+\lambda_2 X).
\]
Choose constants satisfying
\begin{align}
 J_{\rm e}&\ge4[t_a+t_b+2at_a+t_m+(b_{\rm col}+2a^2)t_a+2at_b],\nonumber\\
 J_{\rm i}&\ge z_X(1+2a+2b_{\rm col}+2a^2).
 \label{eq:Jshort}
\end{align}
These control the outgoing coefficient norm after subtracting the free hops. For one exposed end the three rows of Eq.~\eqref{eq:matching} cost at most \(t_a,\ t_b+2at_a,\ t_m+(b_{\rm col}+2a^2)t_a+2at_b\). Indeed the one-spin contraction uses the reduced density \(\id/2\) in E, and the symmetrizer in the exchange term has squared cost three as in Appendix~\ref{app:long}. In U the Frobenius contraction and the norm two of the symmetrizer suffice. Each Bell contraction costs \(\sqrt2\). Substituting the middle row before taking norms produces exactly two copies of \(t_0R_iR_j\) in the last row. For an internal edge, Eq.~\eqref{eq:internalcoef} gives the second line of Eq.~\eqref{eq:Jshort} by writing \(T_{ij}=\ww-R_iR_j\).

Let \(c=7-4X,\ c_{\rm e}=c-J_{\rm e},\ c_{\rm i}=5-2J_{\rm i}\). On the quotient by the vacuum the upper right derivative for \(z(t)=\ee^{-t\hh}z\) satisfies
\begin{equation}
 \partial_t^+\sum_{S\ne\varnothing}\nm{z_S(t)}
 \le-\sum_{S\ne\varnothing}
 \left(c_{\rm e}\frac{o_S}{4}+c_{\rm i}\frac{e_S}{2}\right)\nm{z_S(t)} .
 \label{eq:decayshort}
\end{equation}
In fact the diagonal contributes at least \(7|S|-e_S\), the free hops cost \(Xo_S\), and the rest costs at most \(J_{\rm e}o_S/4+J_{\rm i}e_S\). The derivative argument of Eq.~\eqref{eq:decay} applies at zero blocks too. Since \(|S|=o_S/4+e_S/2\), the quotient spectrum is bounded below by \(\min(c_{\rm e},c_{\rm i})>4\) for the allowances below. The vacuum spans an invariant line and the similarity is invertible at finite volume. This identifies the lowest eigenvalue and proves simplicity and the gap.

For the initial column \(V=\eta^{(1)}+v^-\) in Eq.~\eqref{eq:commoncolumns} use
\begin{align}
 W_0&\ge1+\lambda_1r,\qquad b_0^-\ge\lambda_1(r-p+r^2),\nonumber\\
 b_1^-&\ge\lambda_1(r-\chi_{\rm E}p+h_2+3r^2+2rh_2).
 \label{eq:Vshort}
\end{align}
Here \(W_0\) controls the singleton part both as a matrix on labels and in the sum of tensor norms for one label. Indeed a pair contributes a matrix with norm at most \(\lambda_1\) times its tensor norm, and each displacement acts by a translation. The same factor bounds the fixed-sign partial tensor of a larger vacuum term. The expression for \(L(v^-)\) in Appendix~\ref{app:local} shows that the nonsingleton mass costs \(b_0^-\). For the mass weighted by support size, a linear term costs \(|S|-1\), and an ordered product costs at most \(|S|+|S'|-1\). This gives \(b_1^-\) for nonsingletons in E and for the entire correction \(v^-\) in U. In E we add the two charge contributions in norm. The following entries satisfy Eqs.~\eqref{eq:Jshort} and \eqref{eq:Vshort}.
\begin{center}
\begin{tabular}{@{}l@{\hspace{0.95em}}r@{\hspace{0.95em}}r@{\hspace{0.95em}}r@{\hspace{0.95em}}r@{\hspace{0.95em}}r@{}}
\toprule
Case & \(J_{\rm e}\)&\(J_{\rm i}\)&\(W_0\)&\(b_0^-\)&\(b_1^-\)\\
\midrule
\(\mathrm E\)&.790&.472&1.094&.0195&.0625\\
\(\mathrm U\)&.594&.355&1.105&.0196&.159\\
\bottomrule
\end{tabular}
\end{center}

Write \(C_v=G_+(v)\), \(H_v=4C_v\) in E and \(H_v=4\sqrt2 C_v\) in U. For both use the slightly enlarged internal cost
\(I_v=2z_X\sqrt{v^2+(2d_v+\rho v)^2}\).
The translation argument following Eq.~\eqref{eq:internalres} gives
\begin{equation}
 \nw{\err(z)\phi}\le\bar q\sum_S
 (H_v o_S/4+ I_v e_S)\nm{z_S}.
 \label{eq:physicalshort}
\end{equation}
The right side counts one origin and one label, with the charge convention above. For the basis singleton column \(\eta^{(1)}\) the sharper cost \(4C_v\bar q\) follows directly from Eq.~\eqref{eq:Gbound} by summing four incidences at a center with Cauchy--Schwarz. For a matrix acting on the labels of that column, multiply this bound by its operator norm.

\subsection{Deletion and energy comparison}

We show that \(\nw{R^-\phi}\le4 L_v\bar q\), where
\begin{equation}
 L_v=\min\left\{G_-(v),\ 
 \sqrt{(Xv)^2+2d_v^2+(3X/2+\sqrt2 Xd_v)^2}
       +\sqrt{J_1(v)^2+J_2(B_-,v)^2}\right\}.
 \label{eq:Lshort}
\end{equation}
For the second estimate, sum the leading rows of Eq.~\eqref{eq:rows} at a center before taking the norm. In \(\bb^{-}\) the longitudinal and transverse outputs have vacant and occupied center, respectively, and their stacked norms are \(\sqrt2,\sqrt2 X\). The \(\llzero\) output has both ends vacant. For the two vacant-center terms one can first combine their orthogonal rows on each bond and then sum the four neighbors. This gives \(\sqrt{(Xv)^2+2d_v^2}\) in units \(4\bar q\).

For the occupied center, put \(J_s^{\rm cr}=\sum_{j\sim i}c_{js}\). The two exchange rows from \(\mm^{-}\) for label \(\sigma\) are, up to signs, \(2xJ_{-\epsilon\sigma}^{\rm cr}u_{i\sigma}\) at center spin \(\sigma\) and \(x\sum_s J_{\epsilon s}^{\rm cr}u_{is}\) at the opposite spin. This follows by applying Eq.~\eqref{eq:T} to a center excitation with the neighbor vacant. At output occupation \(k\) among four neighbors, a row has at most \(k\) predecessors and each input at most \(5-k\) destinations, even for the summed spin since the output fixes the sign at the written site. The squared incidence norm is at most \(k(5-k)\le6\). The two labels therefore give a total squared bound \((4\cdot6+2\cdot6)X^2\bar q^2\). Adding the occupied part of \(\bb^{-}\) gives \(3X/2+\sqrt2 Xd_v\) in the same units. Combine the two center grades in squares, then add the subtraction terms bounded in Eq.~\eqref{eq:Gbound}. This proves Eq.~\eqref{eq:Lshort}.

Reserve \(\delta_2=.0032>\delta_1\). By Eq.~\eqref{eq:delete},
\begin{align}
 D_v&=4L_v+\chi_{\rm E}\,4rC_v/\sqrt2+
          b_1^-\max(H_v,2I_v)+\delta_2,\nonumber\\
 \nw{(7-\xi)D\phi}&\le D_v\bar q .
 \label{eq:Dshort}
\end{align}
Indeed in E the singleton correction acts by a convolution of norm at most \(r/\sqrt2\) on the singleton residual. Apply Eq.~\eqref{eq:physicalshort} to the remaining terms, using \(|S|=o_S/4+e_S/2\). Projection of \(([h,D]+7D)\phi+D(h-u)\phi\) onto \(e'\) gives the desired multiplier, with Eq.~\eqref{eq:tilt} paying for the last term. The estimates before this last operation also hold on a single vector. The uniform check below gives \(D_v<4.8\). The second version of Eq.~\eqref{eq:kappa} gives \(\kappa>.7387\), and \(C_F\le7+4.8+8(1+z_X)\le31\kappa\). Equation~\eqref{eq:energycomp} proves the energy bound.

\subsection{Creation and a common spectral weight}

Propagate \(V\) by \(\ee^{-t\hh}\). Subtract the evolution of its initial singleton part under \(7\id\) plus the free hopping. That free column has both of the norms in the definition of \(W_0\) bounded by \(W_0\ee^{-ct}\), by the four-neighbor hopping sum. The remainder \(z^{\rm rem}(t)\) includes all regenerated singletons. Its initial mass is at most \(b_0^-\), and the forcing from the free column is at most \(J_{\rm e}W_0\ee^{-ct}\). Odd parity excludes the vacuum.

For a Laplace argument \(p'\) put \(y'=p'-\delta_2\), \(y'_-=\min(y',0)\) and assume \(y'>-\min(c,c_{\rm e},c_{\rm i})\). Multiply Eq.~\eqref{eq:decayshort} with the forcing included by \(\ee^{-y't}\) and integrate. Discarding the nonpositive terminal term and using \(y'\ge |S|y'_-\) for every nonempty support gives
\begin{equation}
 \int_0^\infty\!\ee^{-y't}\sum_S
 \left[(c_{\rm e}+y'_-)\frac{o_S}{4}+
       (c_{\rm i}+y'_-)\frac{e_S}{2}\right]\nm{z^{\rm rem}_S(t)}\,\dd t
 \le b_0^-+\frac{J_{\rm e}W_0}{c+y'} .
\end{equation}
Thus \(\mathcal X(t)=\err(\ee^{-t\hh}V)\ee^{-t(h-u)}\phi\) admits an envelope \(\nw{\mathcal X(t)}\le k_v(t)\bar q\) with
\begin{align}
 \int_0^\infty\ee^{-p't} k_v(t)\,\dd t
 &\le P_v(p')=\frac{4C_v W_0}{c+y'}\nonumber\\
 &\quad+\max\left(\frac{H_v}{c_{\rm e}+y'_-},
             \frac{2I_v}{c_{\rm i}+y'_-}\right)
        \left(b_0^-+\frac{J_{\rm e}W_0}{c+y'}\right).
 \label{eq:Pshort}
\end{align}
Explicitly take the sum in Eq.~\eqref{eq:physicalshort} for the remainder, add \(4C_vW_0\ee^{-ct}\) for the free part and multiply by \(\ee^{\delta_2 t}\). Equation~\eqref{eq:tilt} applies after bounding the entire residual on the original packets.

Set \(p_{\rm piv}=3.4\). For \(\xi\in\mathcal I\) both \(p_{\rm piv}\) and \(2\xi-p_{\rm piv}\) lie in the stated domain, since the least \(y'\) is \(-3.2772\). At each packet and output, weighted Cauchy--Schwarz in Eq.~\eqref{eq:propagate} yields
\[
 \frac{\nm{\Pi_{e'}L(V)\phi}^2}{P_v(2\xi-p_{\rm piv})}
 \le\int_0^\infty\ee^{-p_{\rm piv}t}\nm{\Pi_{e'}\mathcal X(t)}^2/k_v(t)\,\dd t .
\]
Zero-envelope times contribute zero almost everywhere. Now sum over the selected outputs and integrate the packets. Applying the envelope and Eq.~\eqref{eq:Pshort} at \(p_{\rm piv}\) bounds the result by \(P_v(p_{\rm piv})\bar q^2\). Together with Eq.~\eqref{eq:Dshort} this gives
\begin{align}
 f_-(\xi)&=(7-\xi)^2/D_v^2,\qquad
 f_+(\xi)=
 \begin{cases}
  [P_v(p_{\rm piv})P_v(2\xi-p_{\rm piv})]^{-1},&\xi\in\mathcal I,\\
  0,&\text{otherwise},
 \end{cases}\nonumber\\
 \nw{\sqrt{f_-}D\phi}&\le\bar q,\qquad
 \nw{\sqrt{f_+}L(V)\phi}\le\bar q .
 \label{eq:fshort}
\end{align}

\lead{Uniform separation}
For each \(v\) we can choose a single \(\alpha\in(0,1)\), independent of \(\xi\), such that
\begin{equation}
 \alpha f_-(\xi)+(1-\alpha)f_+(\xi)>Z_B
 \quad\text{for all real }\xi ,
 \label{eq:separation}
\end{equation}
with \(Z_B=1.036\) in E and \(1.108\) in U. We give the finite certificate in detail because testing a discrete set of losses would leave a gap in the argument.

Divide \([0,1]\) into 1024 equal closed intervals. Bound \(v\) at the right and \(\sqrt{1-v^2}\) at the left of each interval in all the nonnegative expressions above. This gives upper values \(D',A',P'_0\) for \(D_v,4C_vW_0,P_v(p_{\rm piv})\), and upper numerators in both pairs \((R',r')=(H_v,c_{\rm e}),(2I_v,c_{\rm i})\). For the two tails impose \(\alpha(7-.063)^2>Z_B(D')^2\) and \(49\alpha>Z_B(D')^2\). Split \(\mathcal I\) at \((p_{\rm piv}+\delta_2)/2\). On each piece set
\begin{align*}
 y'&=2\xi-p_{\rm piv}-\delta_2,\quad C'=c+y',\quad B'=r'+y'_-,\\
 T'&=B'C',\qquad M'=A' B'+R'(b_0^- C'+J_{\rm e}W_0).
\end{align*}
For each pair the branch of the upper bound in Eq.~\eqref{eq:Pshort} is \(M'/T'\), with both polynomials positive. Clearing denominators, test both polynomials of degree at most three,
\[
 q_\alpha(\xi)=
 \left(\frac{\alpha(7-\xi)^2}{(D')^2}-Z_B\right)P'_0 M'
                   +(1-\alpha)T'>0 .
\]
On a panel \([a',b']\) of length \(h'\), the degree-three Bernstein coefficients are
\[
 q_\alpha(a'),\quad q_\alpha(a')+h'q_\alpha'(a')/3,\quad
 q_\alpha(b')-h'q_\alpha'(b')/3,\quad q_\alpha(b').
\]
Positivity suffices since the basis is nonnegative and sums to one. Subdivide both pieces five times by midpoint interpolation. Within each \(v\)-interval, both branches on all 64 panels must share the same \(\alpha=j/10^6\). For every coefficient with values \(u_0,u_1\) at \(\alpha=0,1\), intersect the integer constraints \((10^6-j)u_0+ju_1>0\) with \(280000\le j\le980000\) and the tail constraints. Taking the integer midpoint gives the following enclosures.
\begin{center}
\begin{tabular}{@{}l@{\hspace{0.95em}}r@{\hspace{0.95em}}r@{\hspace{0.95em}}r@{\hspace{0.95em}}r@{}}
\toprule
Case & Upper bound on \(D_v\) & Fewest feasible integers & Minimum \(\alpha\)&Maximum \(\alpha\)\\
\midrule
\(\mathrm E\)&4.720830&8613&.314154&.687516\\
\(\mathrm U\)&4.783768&6824&.328192&.714043\\
\bottomrule
\end{tabular}
\end{center}

Finally let \(g(\xi)=\sqrt{(1-\alpha f_-(\xi)/Z_B)_+}\). It vanishes off \(\mathcal I\), is at most one, and satisfies \(g^2\le(1-\alpha)f_+/Z_B\). Since \(g^2\ge1-\alpha f_-/Z_B\), the deletion estimate gives \(\nw{gD\phi}^2\ge(1-\alpha/Z_B)\bar q^2\). Use Eq.~\eqref{eq:fshort} and \(\nw{D\phi}=\bar q\) to obtain
\begin{equation}
 \nw{\outI A\phi}\ge\nw{gD\phi}-\nw{gL(V)\phi}
 \ge \left(\sqrt{1-\alpha/Z_B}-\sqrt{(1-\alpha)/Z_B}\right)\bar q .
\end{equation}
Rationalizing shows the factor increases with \(\alpha\). Its lower bounds exceed .021 in E and .060 in U. This completes Lemma~\ref{lem:packet}.

\clearpage
\section{Reproducing the finite verifications}\label{app:arith}

The Supplemental Material consists of a single Python file, \texttt{verify.py}, which checks the finite inequalities used in the proof of Theorem~\ref{thm:spin}. It requires Python~3.10 or later and uses only the standard library. All parameters are included in the script.

\lead{Running the verifier}
From the directory containing the file, run
\begin{verbatim}
python verify.py
\end{verbatim}
Keep assertions enabled. The script refuses to run with \texttt{-O} or \texttt{-OO}. A failed check stops execution. On success the last line reads
\begin{verbatim}
All finite tests passed.
\end{verbatim}

\lead{Guide to the checks}
The program uses integer and rational arithmetic, integer square roots, and outward rounding. It requires no numerical diagonalization.
\begin{center}
\small
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}l@{\hspace{1.2em}}l@{}}
\toprule
Routine & Quantity checked\\
\midrule
\texttt{pair\_certificate} & Four-site coefficients and tail bound, Eq.~\eqref{eq:fourbounds}\\
\texttt{local}, \texttt{stars} & Bond identities, Eq.~\eqref{eq:gram}, and local multiplicities\\
\texttt{star}, \texttt{gram}, \texttt{positive} & Six five-site matrix inequalities for Eq.~\eqref{eq:starlmi}\\
\texttt{scalars} & Case L bounds, Eqs.~\eqref{eq:Lvac} and \eqref{eq:jointcost}, and the rate\\
\texttt{Case.budgets}, \texttt{separate} & Cases E and U, including all panels for Eq.~\eqref{eq:separation}\\
\texttt{drift} & Window count and Hilbert--Schmidt bound, Eq.~\eqref{eq:hs}\\
\bottomrule
\end{tabular}
\end{center}

\lead{Rounding in case L}
The inputs to \texttt{scalars} are \((X,p,r_{\rm add},r_4,t_4,j_*,e_*,M_*)\). Its variables \texttt{R}, \texttt{f}, and \texttt{t} denote \(r_2,r_4,t_4\). It rounds square roots used to allocate costs up to multiples of \(10^{-16}\). Any later subtraction, such as that of the direct-pair budget \(\ell_0\), uses the exact amount reserved. The rounded majorants are the chosen allowances. In particular \(\theta\) and \(\iota\) use the same upper physical costs and lower \(c_j\) throughout. The code applies discounts only to the reserved groups at nonnegative reduced prices. Floating-point output is for display only.

\lead{Scope of the checks}
The finite tests certify arithmetic after the analytic reduction. Bounded hopping histories justify testing sides 3 through 20 in Appendix~\ref{app:collision}, and the tail bound applies at every size. The matrix convexity argument in Appendix~\ref{app:long} covers the entire L interval. The Bernstein coefficients and the two exterior bounds in Appendix~\ref{app:short} cover all real losses in E and U. None of these reductions assumes that a coherent input can be replaced by a mixture of energy eigenstates.

For a direct check of the final conversion in Eq.~\eqref{eq:physicalrate}, the three rational bounds obtained from the displayed packet constants are
\[
 \gamma_{\rm L}=\frac{1369}{262136000000000000},\qquad
 \gamma_{\rm E}=\frac{63}{187240000000000},\qquad
 \gamma_{\rm U}=\frac{9}{3276700000000}.
\]
Each exceeds the corresponding rounded rate in Table~\ref{tab:summary}. The routine \texttt{scalars} reports the rate for L, and \texttt{separate} reports the individual rates for E and U. The last numerical line, printed by \texttt{drift}, gives a weaker bound common to E and U using the shared amplitude \(0.0115\).

\clearpage
% References are inline. Suppress REVTeX's automatic auxiliary BibTeX list.
\makeatletter
\let\auto@bib@innerbib\@empty
\makeatother

\end{document}